\documentclass[11pt]{amsart}

\usepackage{amsmath, amssymb, amsthm}

\usepackage[hypertexnames=false,hidelinks,
  pdftitle={Kaplansky's sixth conjecture},
  pdfauthor={1goddogr (Human)},
  pdfkeywords={semisimple Hopf algebra, Kaplansky's sixth conjecture}]{hyperref}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem*{theorem*}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem*{proposition*}{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\sw}[2]{{#1}_{(#2)}}

\newcommand{\Coker}{\operatorname{Coker}}
\newcommand{\Ker}{\operatorname{Ker}}
\newcommand{\Image}{\operatorname{Im}}
\newcommand{\M}{\mathfrak{M}}

\newcommand{\Hom}{\mathrm{Hom}}
\newcommand{\End}{\mathrm{End}}
\newcommand{\Rep}{\mathrm{Rep}}

\newcommand{\id}{\mathrm{id}}

\newcommand{\ev}{\mathrm{ev}}
\newcommand{\coev}{\mathrm{coev}}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\ptr}{\operatorname{ptr}}

\title{Kaplansky's sixth conjecture}
\author[\NoCaseChange{1goddogr}]{\NoCaseChange{1goddogr \textit{(Human)}}}
\dedicatory{in collaboration with \textup{Hoshigumo-chan} (OpenAI dot)}

\date{December 12, 2026}
\thanks{Contact (Twitter): \href{https://x.com/1goddogr}{@1goddogr}.}

\email{1g0dd0gr@gmail.com}


\begin{document}

\emergencystretch=2em
\lefthyphenmin=2\relax
\righthyphenmin=3\relax

\begin{abstract}
We prove Kaplansky's sixth conjecture, which states that for a finite-dimensional semisimple Hopf algebra $H$ over an algebraically closed field of characteristic zero
and every simple $H$-module $V$, \mbox{$\dim V$ divides $\dim H$}.
\end{abstract}

\maketitle

\section{Introduction}

For a finite group $G$, the degree of each irreducible complex representation of $G$ divides $|G|$.
Kaplansky's sixth conjecture asks whether the same divisibility holds for finite-dimensional semisimple Hopf algebras~\cite{kaplansky-bialgebras}.
Etingof, Nikshych and Ostrik proved the strong Frobenius property for weakly group-theoretical fusion categories~\cite{eno-wgt}.
In particular, the conjecture holds when $\Rep(H)$ is weakly group-theoretical,
where $\Rep(H)$ denotes the category of finite-dimensional left $H$-modules.
Meir proved that the conjecture also holds if all basic invariants of $H$ are algebraic integers~\cite{meir-git}.

In this paper, we prove the following theorem.
\begin{theorem*}[$=$ Theorem~\ref{thm:kaplansky-six}]
Let $H$ be a finite-dimensional semisimple Hopf algebra over an algebraically closed field $\Bbbk$ of characteristic zero.
For every simple left $H$-module $V$, we have
\[\dim_{\Bbbk} V \mid \dim_{\Bbbk} H.\]
\end{theorem*}
To prove this theorem, we first show that the eigenvalues of the braid group actions in the Drinfeld center $Z(\Rep(H))$ are algebraic units.
We then use this result to construct norms on morphism spaces in $\Rep(H)$.

\subsection*{Organization of the paper}
The paper is organized as follows.
In Section~\ref{sec:ground-field}, we reduce the problem to the case where the ground field is $\overline{\mathbb{Q}}$.
In Sections~\ref{sec:sphere-rigidity} and~\ref{sec:sphere-periods},
we prove a rigidity theorem for colored spheres (Theorem~\ref{thm:sphere-rigidity}).
As an application, we show that the braid eigenvalues in $Z(\Rep(H))$ are algebraic units (Proposition~\ref{thm:sphere-units}).
In Sections~\ref{sec:trace-center} and~\ref{sec:all-maps}, we construct norms on morphism spaces at each finite place.
In the final Section~\ref{sec:trace-final}, we prove Theorem~\ref{thm:kaplansky-six}.
For each simple $H$-module $J$, we construct an operator with bounded powers
which acts on the $J\boxtimes J$ multiplicity space by $\dim H/\dim J$ times the flip.

\section{Reduction of the ground field}\label{sec:ground-field}
We first reduce the proof of Theorem~\ref{thm:kaplansky-six} to the case
where the ground field is the algebraic closure of the rational number field.
\begin{lemma}\label{lem:reduce-field}
To prove Theorem~\ref{thm:kaplansky-six}, it suffices to prove it over $\overline{\mathbb{Q}}$.
Here we use a fixed embedding $\overline{\mathbb{Q}} \hookrightarrow \mathbb{C}$ when necessary.
\end{lemma}
\begin{proof}
Let $H$ be as in Theorem~\ref{thm:kaplansky-six}.
Since $\Bbbk$ is algebraically closed, $H$ is isomorphic as an algebra to $\prod_{i=1}^s\operatorname{Mat}_{d_i}(\Bbbk)$,
where the $d_i$ are the dimensions of the simple $H$-modules.
Let $A := \prod_i\operatorname{Mat}_{d_i}(\mathbb{Q})$ and let the matrix units be the chosen basis of $A$.
The conditions on a comultiplication, a counit and an antipode
which make $A$ a Hopf algebra are polynomial equations over $\mathbb{Q}$ in the coefficients of these three maps.
These equations are given by the bialgebra axioms and the two antipode identities.
Since the Hopf algebra structure on $H$ gives a solution over $\Bbbk$,
the ideal generated by these equations over $\overline{\mathbb{Q}}$ is proper.
Thus, by the Nullstellensatz, there exists a solution over $\overline{\mathbb{Q}}$.
Since we fixed the multiplication of $A$,
the resulting Hopf algebra has the same dimension and the same simple module dimensions $d_i$ as $H$.
These dimensions do not change under extension of scalars to $\mathbb{C}$.
This proves the assertion.
\end{proof}

\section{Rigidity on colored spheres}\label{sec:sphere-rigidity}

\subsection{Conventions and statements}
Throughout this section and Section~\ref{sec:sphere-periods}, let $H$ be a finite-dimensional semisimple Hopf algebra over $\Bbbk=\overline{\mathbb{Q}}$.
We fix an embedding $\Bbbk \hookrightarrow \mathbb{C}$ and put $N := \dim H$.
For the topological arguments we extend scalars to $\mathbb{C}$ (see Lemma~\ref{lem:reduce-field} for the reduction to algebraic data).
We put
\[M := Z(\Rep(H)),\qquad K := M \boxtimes M^{\mathrm{rev}}.\]
Here $M^{\mathrm{rev}}$ is the category $M$ with the same tensor product,
the braiding $c^{\mathrm{rev}}_{X,Y} = c_{Y,X}^{-1}$ and the inverse twist.
We use the canonical spherical structures and the anomaly-free Reshetikhin--Turaev (RT) theories.
For a spherical fusion category $\mathcal{A}$ as above, we write $\dim\mathcal{A} = \sum_X d_X^2$,
where $X$ runs through the simple objects of $\mathcal{A}$ up to isomorphism and $d_X$ denotes the categorical dimension of $X$.
Thus, we have $\sqrt{\dim M} = N$ and $\sqrt{\dim K} = N^2$.
As a tensor category, $K = \Rep(J)$ for the semisimple involutive Hopf algebra $J = D(H)\otimes D(H)$,
where $D(H)$ denotes the Drinfeld double of $H$.
In particular, the pivotal traces are the ordinary traces of linear maps.
We denote by $\mathbf{1}$ the unit object.

For the involutivity and cosemisimplicity of semisimple Hopf algebras in characteristic zero,
we use the results of Larson and Radford~\cite{lr-semisimple,lr-cosemisimple} (see also~\cite{etingof-gelaki-lifting}).
For the modularity and the dimension of the center, see~\cite[Theorem~10.3 and the following dimension formula]{turaev-virelizier}.
Our RT convention is the ribbon-graph cobordism functor with parametrized marked surfaces;
see Carqueville et al.~\cite[Section~3.1.1, ``Bordisms with ribbon graphs'']{carqueville-rt} and Turaev~\cite[Chapter~IV]{turaev-quantum}.
No positive-definite Hermitian metric on the modular functor is assumed.

Let $(X_i)_{i\in I}$ be a complete set of representatives of the isomorphism classes of simple objects of $M$.
Put
\[Q_i := X_i \boxtimes X_i^*,\quad Q := \bigoplus_i Q_i,\quad \delta = d_Q = \dim(M) = \sqrt{\dim K}.\]
The $Q_i$ are pairwise nonisomorphic simple objects with trivial twist.
Let $r$ be a positive integer divisible by the orders of all twists in $M$,
which are finite by Vafa's theorem~\cite[Theorem~5.1]{etingof-vafa}.
We denote by $\mathbb{N}_0$ the set of non-negative integers.
For $\alpha \in \mathbb{N}_0^I$ with $n=\sum_i\alpha_i \geq 3$,
let $\Gamma_\alpha$ be the framed mapping class group of the sphere with $\alpha_i$ markings of color $X_i$,
allowing permutations only within each color.
Let $\Gamma_\alpha[r]$ be the quotient by the normal subgroup generated by the $r$-th powers of all Dehn twists and marking rotations.
A marking rotation turns the nonzero tangent vector at the marking once.
We choose a disk containing the markings and an order $i_1,\ldots,i_n$ of their colors.
The spaces of conformal blocks for the sphere in these coordinates are
\[V_\alpha := \Hom_M(\mathbf{1},X_{i_1}\cdots X_{i_n}), \qquad W_\alpha := \Hom_K(\mathbf{1},Q_{i_1}\cdots Q_{i_n}).\]
Here and below, we denote the tensor product of objects by juxtaposition.
By cutting along a simple closed curve, we see that the Dehn twist about it acts as a direct sum of twists on simple objects.
Thus, both representations factor through $\Gamma_\alpha[r]$.

We prove the following theorem in Section~\ref{sec:sphere-periods}.
\begin{theorem*}[$=$ Theorem~\ref{thm:sphere-rigidity}]
There exists a constant $c$ depending only on $M$ such that
\begin{equation}\label{eq:sphere-vanishing}
H^1(\Gamma_\alpha[r],W_\alpha^*) = 0 \qquad(\alpha_i \geq c\text{ for all }i).
\end{equation}
\end{theorem*}
As an application of this theorem, we prove the following proposition.
\begin{proposition*}[$=$ Proposition~\ref{thm:sphere-units}]
Let $\alpha \in \mathbb{N}_0^I$ with $\sum_i\alpha_i \geq 3$.
Then all eigenvalues of the action of each element of $\Gamma_\alpha$ on $V_\alpha$ are algebraic units.
\end{proposition*}

To prove Theorem~\ref{thm:sphere-rigidity},
we express the periods of a class on four-point strata in terms of a linear functional which vanishes on Hochschild boundaries.
In this section, we prove a surjectivity result for Hochschild homology.
In Section~\ref{sec:sphere-periods}, we construct the corresponding cocycle.

We identify $W_\alpha$ with $\End(V_\alpha)$ endowed with the conjugation action.
Note that the latter is self-dual by the trace pairing.
To see this, let $Y_j := X_{i_j}$.
On a disk, rigid duality identifies $\Hom(Y_1\cdots Y_n,\mathbf{1})$ with $\Hom(\mathbf{1},Y_n^*\cdots Y_1^*)$.
Transposing an inverse crossing reverses the strand order and gives the crossing of the dual labels in $M^{\mathrm{rev}}$.
The positive half-twist on all $n$ strands in $M^{\mathrm{rev}}$ restores the original order: it conjugates generator $i$ to $n-i$ in the colored braid groupoid.
Marking rotations are inverted as well.
Disk braids and frame rotations map onto the sphere group, since a disjoint auxiliary disk can be fixed by isotopy.
This gives the RT orientation-duality identification.

We orient each seam and give its two sides dual labels.
By coherence, we omit the associativity isomorphisms and often write $XY$ for $X\otimes Y$.
We denote by $\coev_x \colon \mathbf{1} \to x x^*$ and $\ev_x \colon x^*x \to \mathbf{1}$ the coevaluation and the evaluation,
respectively, and use their pivotal variants.
For a simple label $x$, put $V_0(x,x^*) := \Hom(\mathbf{1},xx^*)$.
In the geometric factorization convention with the extra dual annulus line $V_0(x,x^*)^\vee$,
we use the functional $V_0(x,x^*) \to \mathbb{C};\; \coev_x \mapsto 1$,
where $\coev_x$ is the oriented straight ribbon bent at one end.
When we reverse the orientation of the seam, we also transport this line.
This applies also to self-dual labels.
See Godfard~\cite[Definition~2.8 and Remark~2.9]{godfard-semisimplicity}.
For the four-point periods we use the same \emph{uncut} block of all marked points in each smoothing chart,
so no trivalent sewing coefficient is needed.

\subsection{Finiteness over the invariant ring}
We denote by ${}_J\M$ the category of all left $J$-modules, not necessarily finite-dimensional.
We identify $\operatorname{Ind}(K)$ with ${}_J\M$.
Note that every element of a left $J$-module is contained in a finite-dimensional submodule.
For $U\in {}_J\M$, put
\[U^J := \{u\in U \mid h u = \varepsilon(h)u\text{ for all }h\in J\} \cong \Hom_K(\mathbf{1},U).\]
Here we use the same notation for Hom spaces in the ind-category.
We call the map $U \to U^J;\; u\mapsto \Lambda u$ the \emph{Haar projection},
where $\Lambda$ is the integral of $J$ such that $\varepsilon(\Lambda) = 1$.
Since $J$ is semisimple, taking invariants is exact.

Let $B$ be an algebra object in ${}_J\M$ with multiplication $\mu$.
We say that $B$ is \emph{commutative} if $\mu\circ c_{B,B} = \mu$.
In this case, $R := B^J$ is contained in the center of $B$ by the naturality of the braiding.
Note that a grading does not introduce any sign.
By a module map over an algebra object, we mean a module map which is also $J$-linear.

We first prove the following lemma.
\begin{lemma}\label{lem:sphere-free-bound}
Let $B\neq 0$ be a commutative algebra object in $\operatorname{Ind}(K)$ and let $X\in K$.
If there exists a monomorphism $B^{\oplus n} \to XB$ of right $B$-modules, then $n \leq d_X$.
\end{lemma}
\begin{proof}
We may assume that $n>0$.
Let $\mu$ denote the multiplication of $B$.
For $X,Y\in K$, the tensor product isomorphism for the free modules $F_B(X) := X B$ is given by moving $B$ past $Y$ by $c_{B,Y}$ and multiplying the two copies of $B$.
Here we regard a right $B$-module as a left $B$-module by composing its right action with $c_{B,-}$.
Tensoring over $B$ with $F_B(X)$ on either side is exact on the underlying objects.
On the left it is given by $X\otimes -$, and on the right we use the isomorphism $B X\overset{c_{B,X}}{\longrightarrow} X B$ of left $B$-modules.
Thus, the $m$-fold tensor power of the monomorphism over $B$ is monic, since every source and target factor is free.

Let $u_i\colon \mathbf{1} \to X B$ be the restrictions of the given map to the units of the summands.
We show that the negative braid $F_B(c_{X,X}^{-1})$ interchanges the factors in a product of two of the $u_i$.
For $u \colon \mathbf{1} \to Y B$, we have
\[(c_{Y,X}^{-1}\otimes \id_B)\circ (\id_X \otimes u) = (\id_Y \otimes c_{B,X})\circ (u\otimes \id_X)\]
by the hexagon and naturality.
For $v \colon \mathbf{1} \to XB$, the product $v\star u$ in $XYB$ is $(\id_{XY}\otimes \mu)\circ (\id_X\otimes u\otimes \id_B)\circ v$,
by naturality of $c_{B,YB}$ at $u$ and $\mu\circ c_{B,B} = \mu$.
Thus, the displayed identity gives $(c_{Y,X}^{-1}\otimes \id_B)\circ (v\star u) = u\star v$.

Therefore, the algebra of braid operators on $X^{\otimes m}$ maps onto the image of $\mathbb{C}[\mathfrak{S}_m]$ acting by place permutations on $(\mathbb{C}^n)^{\otimes m}$.
Indeed, any relation among the braid operators restricts to a relation on the submodule $B^{\oplus (n^m)}$.
The former algebra has dimension at most $d_X^{2m}$.
By counting the orbits on pairs of words, we see that the commutant of the latter has dimension $\binom{m+n^2-1}{n^2-1}$.
Thus, by the semisimplicity of the permutation representation and the Cauchy--Schwarz inequality,
the dimension of the latter algebra is at least $n^{2m}/\binom{m+n^2-1}{n^2-1}$.
Taking the $2m$-th roots and letting $m$ tend to infinity, we obtain the assertion.
\end{proof}

We need the following fact about $J$-module algebras.
\begin{lemma}\label{lem:sphere-idempotent}
Let $J$ be as above.
\begin{enumerate}
    \item The Jacobson radical of a finite-dimensional unital $J$-module algebra is $J$-stable.
    \item If a nonzero $A\in K$ has an associative multiplication $A\otimes A \to A$ in $K$ which is surjective, then $A^J\neq 0$.
    Here we do not assume that $A$ is unital.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $C$ be a finite-dimensional unital $J$-module algebra with action $\rho$, and let $L_a$ denote left multiplication by $a$.
We use the Sweedler notation $\Delta(h) = \sw{h}{1}\otimes \sw{h}{2}$ for $h\in J$.
The regular trace $\lambda\colon C \to \mathbb{C};\; a\mapsto \Tr(L_a)$ is invariant, since
\[L_{h\cdot a} = \rho(\sw{h}{1})\circ L_a\circ \rho(S(\sw{h}{2})),\qquad S(\sw{h}{2})\sw{h}{1} = \varepsilon(h)1\]
by involutivity.
We claim that the radical of the pairing $\lambda(ab)$ is the ordinary Jacobson radical of $C$.
Calculating the trace along a composition series of the regular module,
we see that the ordinary trace of each simple matrix block of the semisimple quotient occurs with positive multiplicity.
The first assertion follows from the equivariance of this pairing.

Suppose that $C$ is semisimple as an ordinary algebra.
Then the inverse of the regular trace pairing gives an invariant separability element,
since on a block of size $s$ it is $s^{-1}\sum_{i,j}E_{ij}\otimes E_{ji}$.
Thus, every epimorphism of right $C$-modules in the category splits,
since we can take a $J$-linear section and average it over this element.

To prove the second assertion, we apply the above argument to the unitization $C := \mathbf{1}\oplus A$.
By the augmentation, its radical is contained in $A$.
The image of $A$ in the semisimple quotient is nonzero, since the radical is nilpotent and the multiplication of $A$ is surjective.
Thus, there exists a $J$-linear right-module projection from the regular module of the quotient onto this augmentation ideal.
Its value at the unit is a nonzero invariant, which lifts to $A$ by exactness of invariants.
For the corresponding categorical radical criterion see Coulembier--Stroi\'nski--Zorman~\cite[Theorem~7.1]{coulembier-exact}.
\end{proof}

Using these lemmas, we prove the following finiteness result.
\begin{proposition}\label{prop:sphere-finiteness}
Let $B = \bigoplus_{j\geq 0} B_j$ be a graded algebra object in $\operatorname{Ind}(K)$ with $B_0 = \mathbf{1}$ and $\mu\circ c_{B,B} = \mu$.
Suppose that $B$ is generated by the finite-dimensional object $B_1$.
Then $R$ is finitely generated as an algebra and $B$ is finitely generated as an $R$-module.
\end{proposition}
\begin{proof}
In this proof, we consider only $J$-stable ideals and right ideals.
We first show that if $B$ has no invariants of positive degree, then $B$ is finite-dimensional.
Suppose to the contrary that $B$ is infinite-dimensional.
Then all graded pieces are finite-dimensional and nonzero, and every product $B_i B_j \to B_{i+j}$ is surjective.
Let us take a graded ideal maximal among those with infinite-dimensional quotient.
Such an ideal exists by Zorn's lemma, since the union of any chain of these ideals still leaves every finite piece nonzero.
We replace $B$ by this quotient, which satisfies the same hypothesis by the exactness of invariants.
Every nonzero graded ideal now contains $B_{\geq t} = \bigoplus_{j\geq t} B_j$ for some $t$,
and every graded right ideal is two-sided by braided commutativity.

Since $K$ has only finitely many simple objects up to isomorphism, there exists a simple object $X$ such that $\Hom(\mathbf{1},X B_j)\neq 0$ for infinitely many $j$.
We take $n>d_X$ nonzero maps of this form in distinct degrees.
By Lemma~\ref{lem:sphere-free-bound}, their right $B$-linear extension has nonzero kernel,
which is graded after shifting each copy of the source by the corresponding degree.
Among the sublists whose right $B$-linear extension has nonzero kernel, we take a minimal one.
Such a list contains at least two maps.
Indeed, if it consisted of a single map, the nonzero image $E \subset B_j$ of the corresponding map $X^*\to B_j$ would satisfy $EB_{\geq t} = 0$ for some $t$,
whereas $EB\supset B_{\geq u}$ for some $u$.
This gives $B_{\geq u+t} = B_{\geq u}B_{\geq t} = 0$, a contradiction.

By the minimality of the sublist, each coordinate projection is injective on the graded kernel,
and its image is a nonzero right ideal of finite codimension.
Comparing two such projections, we obtain a right $B$-linear isomorphism between ideals of finite codimension which shifts the degree.
By the naturality of the braiding, this is also left $B$-linear.
Interchanging the two projections if necessary, we may assume that the shift $h$ is positive.
Thus, by restricting to sufficiently large degrees, we obtain a bimodule isomorphism
\[T \colon B_{\geq t}\overset{\sim}{\longrightarrow} B_{\geq t+h}\]
of degree $h$, $t>0$.
Since $T$ is a bimodule map, the image of $T-\id$ is a two-sided ideal of the nonunital algebra $B_{\geq t}$.
In the quotient, each vector is identified with its image under $T$.
The quotient has underlying object $\bigoplus_{i=t}^{t+h-1} B_i$, by the colimit of the isomorphisms in each residue class.
Moreover, the multiplication of the quotient is surjective since each vector has a representative in arbitrarily high degree.
This contradicts Lemma~\ref{lem:sphere-idempotent}.

We now consider the general case.
Since the quotient by $R_{>0}B$ has no invariants of positive degree, it is finite-dimensional by the above argument.
Thus, we can take $d>0$ such that $B_d = \sum_{j=1}^d R_j B_{d-j}$.
Multiplying this equality by $B_{n-d}$ and using induction on $n$,
we see that the first $d$ homogeneous components generate $B$ over the subalgebra generated by $R_1,\ldots,R_d$.
Taking invariants, we obtain the assertion for $R$ as well.
\end{proof}

\subsection{The algebra of disk braid coinvariants}
For $Q := \bigoplus_i Q_i$ as in Section~\ref{sec:sphere-rigidity}, put
\[B := T(Q)/(\id-c_{Q,Q})\]
in $\operatorname{Ind}(K)$, where $(\id-c_{Q,Q})$ denotes the ideal generated by the image of $\id-c_{Q,Q}$ in degree two.
By the relations for adjacent crossings, $B$ is commutative in the above sense.
We grade $B$ by the multiplicities of the colors.
We call such a multidegree $\beta \in \mathbb{N}_0^I$ a \emph{content}.
We say that a content is \emph{nonempty} if $|\beta| = \sum_i\beta_i>0$.

The space $B_\beta$ is the quotient of any ordered tensor word of content $\beta$ by the color-preserving braids.
To see this, note that the summands of $T(Q)_\beta$ correspond to all orders of these colors.
The relations identify the summands along all elementary positive and inverse braids, leaving only the loops at one chosen ordering.
Full twists give $\theta_{B_\beta} = \id$, since the individual twists are trivial.
Products for any ordered splitting of the content are surjective.

By Proposition~\ref{prop:sphere-finiteness} applied to the total grading,
$R = B^J = \Hom_K(\mathbf{1},B)$ is central and finitely generated, and $B$ is finite over $R$.
Let $\mathfrak{a} \subset R$ be the homogeneous ideal spanned by the spaces $R_\beta$ for which every $\beta_i>0$.

Recall that a commutative algebra object $A$ of $K$ is called \emph{connected} if $A^J = \mathbb{C}1$ and \emph{\'etale} if its multiplication splits as an $A$-bimodule map in $K$.
A right $A$-module with action $\rho\colon UA \to U$ is called \emph{local} if $\rho \circ c_{A,U}\circ c_{U,A} = \rho$.
We denote by $K_A^{\mathrm{loc}}$ the category of local right $A$-modules.

We show that the localization of $B$ at each maximal ideal not containing $\mathfrak{a}$ has the following property.
\begin{lemma}\label{lem:sphere-local}
Let $\mathfrak{m}$ be a maximal ideal of $R$ with $\mathfrak{a} \not\subset \mathfrak{m}$.
Let $R' = R_{\mathfrak{m}}$ and $B' = B_{\mathfrak{m}}$.
The generators induce an isomorphism of $R'$-modules $R'\otimes Q \to B' ;\; r\otimes x \mapsto r x$, and $B'$ is separable over $R'$.
\end{lemma}
\begin{proof}
Put $A := B/\mathfrak{m}B$.
Since $B$ is finite over $R$, $A$ is finite-dimensional.
Since taking invariants is exact and $(\mathfrak{m}B)^J = \mathfrak{m}$ by the Haar projection, $A$ is connected.
By Lemma~\ref{lem:sphere-idempotent}, the ordinary Jacobson radical $N_0$ of $A$ is $J$-stable.
By the argument using the regular trace in the proof of the same lemma, $\bar A := A/N_0$ is a nonzero connected \'etale algebra.
We can take $s\in R_\gamma$ nonzero at $\mathfrak{m}$ with $\gamma_i>0$ for every $i$.
Its image in $\bar A$ is a nonzero scalar.
Since $s$ is a sum of products of the generators using every color, each map $Q_i\to \bar A$ is nonzero.
The $Q_i$ are distinct simples, so the induced map $Q\to \bar A$ is monic.
The spherical dimensions in $K$ agree with Frobenius--Perron dimensions.
By \cite[Corollary~3.32]{dmno-witt},
\[\operatorname{FPdim} K_{\bar A}^{\mathrm{loc}} = \frac{\dim K}{d_{\bar A}^2}.\]
The left-hand side is at least $1$, while the embedding gives $d_{\bar A}\geq d_Q = \sqrt{\dim K}$.
Hence, $Q\cong \bar A$ and $K_{\bar A}^{\mathrm{loc}} \simeq \mathrm{Vect}_{\mathbb{C}}^{\mathrm{fd}}$.
The right $\bar A$-module $N_0/N_0^2$ has trivial twist, hence is local by balancing since $\theta_{\bar A} = \id$.
If nonzero, it would contain the regular $\bar A$, contradicting $N_0^J=0$ and exactness of invariants.
Nilpotence gives $N_0=0$.

By Nakayama's lemma, the map $R'\otimes Q \to B'$ is surjective.
We define a pairing on $R'\otimes Q$ by multiplying the images of two elements and applying the Haar projection $B'\to R'$.
Modulo $\mathfrak{m}$, this projection is the normalized regular trace of $A$ by connectedness and invariance.
Since $A$ is semisimple, the matrix of the pairing is invertible modulo $\mathfrak{m}$, and hence over the local ring.
Thus, the map has a left inverse and $B'$ is free over $R'$.

The ordinary regular trace form $t(xy) = \Tr_{R'}L_{xy}$ is perfect modulo the maximal ideal and hence perfect.
For dual bases $e_i,e^i$, associativity and symmetry imply that $\sum e_i\otimes e^i$ centralizes the two outer actions.
Since $t(x\sum e_i e^i) = \Tr L_x = t(x)$, multiplication sends this element to $1$.
Therefore, the algebra is separable even if $R$ is not reduced.
\end{proof}

\subsection{Hochschild chains with invariant entries}
We use ordinary Hochschild homology over $\mathbb{C}$.
For $D=R,B$, we write $C_n(D,B) := B\otimes D^{\otimes n}$ with the coefficient in the first position.
We denote by $b_n$ the Hochschild boundary.
For $n\geq 1$, its last term is the map
\[C_n(D,B) \longrightarrow C_{n-1}(D,B);\; e\otimes a_1\otimes \cdots\otimes a_n \longmapsto (-1)^n a_ne\otimes a_1\otimes \cdots\otimes a_{n-1}.\]

We prove the following proposition.
\begin{proposition}\label{prop:sphere-hh}
Put
\[U := \Coker (\mathrm{HH}_3(R,B) \longrightarrow \mathrm{HH}_3(B,B)),\]
where the map is induced by inserting central entries.
Then $U$ is a finite multigraded $R$-module and
\begin{equation}\label{eq:hh-surjectivity}
U_\alpha = 0\quad(\alpha_i\gg0\text{ for all }i).
\end{equation}
\end{proposition}
\begin{proof}
For an ordinary algebra $D$, put $D^e := D\otimes D^{\mathrm{op}}$.
Since $B^e$ is finite over the noetherian ring $R^e$,
we may use resolutions by finite free modules through degree four to compute the Tor groups.
Thus, $U$ is a finite $R$-module.

At a maximal ideal $\mathfrak{m}$ as in Lemma~\ref{lem:sphere-local}, we localize both copies of $R$ at $\mathfrak{m}$.
This computes the localization of the Tor groups because the two central actions agree on the coefficient module.
With $R',B'$ as in that lemma, put $S = (R')^e,\ T = (B')^e$.
Then $T$ is flat over $S$, and
\[T \otimes_S R'\longrightarrow B'\]
is multiplication $B'\otimes_{R'}B'\to B'$, split $T$-linearly by separability.
Consequently
\[\mathrm{Tor}^{S}_3(B',R') = \mathrm{Tor}^{T}_3(B',T \otimes_S R') \longrightarrow \mathrm{Tor}^{T}_3(B',B')\]
is surjective.
To identify the map, we extend the bar resolution of $R'$ by $T$, multiply the two outside factors into $B'$,
and insert the internal factors by $R'\hookrightarrow B'$.
This is a map of projective resolutions lifting the displayed multiplication.
On chains it gives precisely the insertion of central entries.
The original bar resolutions, localized at both outside actions,
map to the local bar resolutions by the natural localization maps on the inner factors, hence induce the same comparison on homology.

Thus, by the Nullstellensatz and the finite generation of $U$, we have $\mathfrak{a}^h U = 0$ for some $h$.
We fix finite homogeneous generating sets of $R$ and $U$.
For all $\alpha_i$ sufficiently large, a monomial contributing to $U_\alpha$, after the bounded shift by a generator of $U$,
can be partitioned into $h$ subproducts whose multidegrees are positive in every coordinate, and a remainder.
At each step choose at most one factor for each coordinate.
This reduces each coordinate by at most $|I|$ times the largest coordinate of the multidegrees of the chosen generators of $R$.
Therefore, \eqref{eq:hh-surjectivity} holds even if $R$ has several components or nilpotents.
\end{proof}

\section{Periods on the boundary of the moduli space of spheres}\label{sec:sphere-periods}

\subsection{Canonical one-forms and their restrictions}
In this section, we prove Theorem~\ref{thm:sphere-rigidity} and Proposition~\ref{thm:sphere-units}.
We denote by $M_{0,n}$ the moduli space of smooth genus-zero curves with $n$ ordered markings and by $\overline M_{0,n}$ its stable compactification.
Following Godfard~\cite[Section~2]{godfard-semisimplicity},
we use the smooth proper Deligne--Mumford (DM) stacks of twisted stable curves $\mathfrak{X}_{g,n} := \mathcal{M}_g^n(r)$ with $r$-th roots of the nodal smoothing parameters and of the tangent lines at the markings.
Their fundamental groups are the parametrized mapping class groups modulo $r$-th powers of twists.
Clutching is algebraic, and the block local systems factor along it with the annulus factors specified above.
We use ordered markings,
retaining the actions of the finite inertia (automorphism) groups even after trivializing a marking or node root at a point.
The stacks are compact K\"ahler orbifolds,
and the block systems and their duals are semisimple by Godfard~\cite[Theorem~1.1]{godfard-semisimplicity}.

We recall the following facts on harmonic one-forms (see~\cite[Theorem~4.27 and Remark~5.4]{godfard-rigidity}).
Let $E$ be a semisimple complex local system on a smooth proper K\"ahler algebraic DM stack.
Every first cohomology class with coefficients in $E$ has a canonical harmonic representative.
The pullback of $E$ by an algebraic map from such a stack is also semisimple.
Taking the canonical representative commutes with these pullbacks, direct sums and morphisms of semisimple local systems.
By uniqueness, the direct sum of harmonic metrics gives the direct sum of the canonical lifts.
For a morphism $u\colon E\to F$ of local systems,
we apply naturality under isomorphisms to the automorphism
$E\oplus F \to E\oplus F ;\; (x,y) \mapsto (x,y+u x)$ and the class $(\tau,0)$.
The second component gives naturality for $u$.
A pluriharmonic metric gives the decomposition $D=D'+D''$ of the flat connection from nonabelian Hodge theory, with proportional Laplacians.
Closedness under both $D'$ and $D''$ characterizes harmonic one-forms by the K\"ahler identities: the adjoint of wedging with the K\"ahler form vanishes on one-forms.
In this degree the functorial statement does not require maps to preserve a chosen K\"ahler metric.

In degree one, cohomology agrees with the cohomology of the orbifold fundamental group.
For a path $\gamma\colon x \to y$, we denote by $T_\gamma \colon E_y \to E_x$ the inverse of parallel transport.
We write paths in the order in which they are traversed.
For a closed one-form $\omega$, put $b(\gamma) := \int_\gamma\omega$ in the parallel trivialization at $x$
and consider the affine map $A_\gamma\colon E_y \to E_x ;\; z \mapsto T_\gamma z+b(\gamma)$.
Then $A_{\gamma\eta} = A_\gamma \circ A_\eta$, since $b(\gamma\eta) = b(\gamma)+T_\gamma b(\eta)$.
The cohomology class is zero precisely when all $A_\gamma$ for loops based at $x$ have a common fixed point.
For the canonical harmonic representative a restriction by an algebraic map as above vanishes identically if its class is zero.

We use the following lemma to compare the restrictions of a harmonic one-form.
\begin{lemma}\label{lem:sphere-slice}
Let $A,D,Z$ be smooth proper K\"ahler algebraic DM stacks and let $f \colon A\times D \to Z$ be an algebraic map.
Let $E$ be a semisimple complex local system on $Z$
and let $\omega$ be the canonical harmonic representative of a degree-one class with coefficients in $E$.
For $d\in D$, consider the map $f_d\colon A \to Z;\;a \mapsto f(a,d)$.
For a path $\gamma \colon d \to d'$ in the orbifold $D$, parallel transport along $f(a,\gamma)$ gives a flat isomorphism
\[P_\gamma \colon f_d^*E \longrightarrow f_{d'}^*E.\]
Then
\begin{equation}\label{eq:slice-restriction}
f_{d'}^*\omega = P_\gamma f_d^*\omega.
\end{equation}
\end{lemma}
\begin{proof}
By homotopy invariance with local coefficients, \eqref{eq:slice-restriction} holds in cohomology.
This follows, for example, by applying the prism operator to the classifying spaces.
Note that the homotopy need not be algebraic.
Since its endpoints are algebraic maps,
the pullbacks of the local systems are semisimple and the pullbacks of the forms are the canonical representatives.
Since taking these representatives commutes with $P_\gamma$, we obtain \eqref{eq:slice-restriction} as an equality of one-forms.
Paths include automorphisms of an object in the stack.
If a permutation of markings preserves the class, one may also identify the endpoint by that permutation with its equivariance isomorphism.
\end{proof}

\subsection{Clutching and disk braid coinvariants}
We fix $\alpha$ satisfying \eqref{eq:hh-surjectivity} with $n\geq 5$, and put $\mathcal{X}_s := \mathfrak{X}_{0,s}$.
Let $E := W_\alpha^*$ be the dual of the local system of conformal blocks.
The restriction map from the group in \eqref{eq:sphere-vanishing} to $H^1(\mathcal{X}_n,E)$ is injective.
Indeed, the subgroup normally generated by the twist powers in the ordered group is stable under all color-preserving permutations,
and finite-index restriction is injective in characteristic zero.
Let us take a class in the cohomology group in \eqref{eq:sphere-vanishing}.
Its canonical harmonic representative $\omega$ on $\mathcal{X}_n$ is equivariant for these permutations.

For $t=4,5$, we write $\alpha = \sum_{j=1}^t\beta_j$ as a sum of nonempty contents and put $h_j := \sum_i\beta_{j,i}$.
We partition the markings into ordered lists with these contents.
If $h_j\geq 2$, we attach an $(h_j+1)$-pointed sphere carrying the $j$-th list at the $j$-th marking of a central $t$-pointed sphere.
If $h_j=1$, we leave this marking unchanged.
Thus, we obtain a map
\[f \colon \mathcal{X}_t\times \prod_{j:h_j\geq 2}\mathcal{X}_{h_j+1} \longrightarrow \mathcal{X}_n.\]
In the root construction of Godfard~\cite[Remarks~2.3 and~2.5]{godfard-semisimplicity},
we take the tensor product of the two tangent roots with zero section at each new node.
Note that in the equation $zw=t'$, the normal coordinate $t'$ transforms by the product of the two branch derivatives.
We retain all other node and marking roots.
Each edge of a stable genus-zero tree is determined by its partition of the leaves.
Thus, clutching is compatible with tree refinement up to the canonical isomorphisms of tensor products of lines.
Changing the identification at a node acts by a power of its twist.

We keep each list consecutive in a cyclic order and write $\ell_{j,a}$ for its colors.
Smoothing the new nodes radially in oriented collars with specified roots identifies the fiber of $f^*W_\alpha$ at smooth factors with
\[\mathcal{H} := \Hom_K(\mathbf{1},U_1\otimes \cdots \otimes U_t), \qquad U_j := Q_{\ell_{j,1}}\otimes \cdots \otimes Q_{\ell_{j,h_j}}.\]
We use this uncut sphere throughout, with no dimension or Frobenius--Schur factor at a node.

We lift paths in the smooth factors to tangent frames and their roots, keeping the endpoint identifications, including permutations.
In this way, we obtain all loops modulo $r$-th powers~\cite[Remarks~2.3, 2.5 and~2.7]{godfard-semisimplicity}.
We smooth along the framed directions at a uniformly small radius on each compact path;
coordinate germs with the same derivative can be interpolated after shrinking the collars.
In the coordinate disk $\Delta_u$ of a root chart $u^r=t'$, the maps $\Delta_u \to \Delta_u;\; u\mapsto \tau u$, $1\geq \tau\geq 0$, give a homotopy preserving endpoint identifications.
A full turn of one branch frame winds $t'$ once and specializes to the corresponding root automorphism.

Thus, motions of the central marks carry the disks rigidly, giving the braidings and twists of the $U_j$ by the hexagon and balancing.
They may be read as disk braids by fixing a disjoint auxiliary disk.
Motions in a complementary disk act by ribbon braids on its list alone.
Even for two leaves, when the ordered three-point factor has no continuous moduli,
the output framing gives the full two-leaf twist by inertia.
Exchanging equal colors uses a path to the permuted marking and its endpoint isomorphism: the smoothed half braid is determined up to full twists and marking rotations,
not by taking a square root of a twist scalar.

We next show that the restriction of $\omega$ can be described in terms of disk braid coinvariants.
\begin{lemma}\label{lem:sphere-descent}
Let $d$ be a point of the product of the complementary factors and let
\[p \colon \mathcal{H} \longrightarrow \overline{\mathcal{H}} = \Hom_K(\mathbf{1},B_{\beta_1}\otimes \cdots \otimes B_{\beta_t})\]
be the quotient map.
There is a unique harmonic one-form $\bar\omega$ on $\mathcal{X}_t$ with values in the dual of the quotient system
such that $f_d^*\omega = p^\vee\bar\omega$, where $p^\vee$ is the dual map.
Under the identifications above $\bar\omega$ is independent of the complementary choices and of the assignment of ordered markings of the given colors to the lists.
\end{lemma}
\begin{proof}
By \eqref{eq:slice-restriction}, the form is invariant under motions in each complementary disk.
By taking parallel transport along the ordered lift and then applying the permutation at the endpoint,
we see that the form is invariant under all color-preserving disk braids.
The kernel of each quotient map is a sum of images of differences between braid operators and the identity map.
Since the spaces are finite-dimensional, it suffices to take a finite sum.
The functor $\Hom_K(\mathbf{1},-)$ is exact, and hence preserves the resulting cokernel.
This proves the existence and uniqueness of the factorization.

Naturality of block crossings and twists makes the quotient flat in the central variable.
For the same reason, splittings in $K$ of the maps $U_j \to B_{\beta_j}$ induce a splitting of local systems on $\mathcal{X}_t$.
The descended form is therefore harmonic.
For different specializations of the disks, we use \eqref{eq:slice-restriction} and the fact that discrepancies between paths act by disk braids.
To compare assignments of markings,
we choose color-preserving bijections of the ordered leaf lists and use the original permutation equivariance.
The remaining ambiguity again acts by disk braids.
\end{proof}

For $t=4,5$, we use the \emph{real chamber}, that is,
the connected component of $M_{0,n}(\mathbb{R})$ determined by the cyclic order of the leaves up to reversal.
If we fix three leaves at $0,1,\infty$, the other leaves vary in ordered intervals.
Thus, the smooth chamber is contractible.
We choose continuous marking directions, noting that the leaf twists are trivial.
At each nodal corner, we choose the smoothing signs which restore the given order.
Transition functions between inward smoothing coordinates for a given divisor are positive units, with unique positive $r$-th roots.
Hence roots extend consistently along the edges and at simultaneous collisions.
Approaching a corner by any two inward paths gives the same identification with $\mathcal{H}$,
by parallel transport in the smooth chamber followed by passage to the limit in a common product root chart.
Changing the lift at a node acts by a power of the twist on the tensor product for that group of markings.
It acts trivially on the quotient $B_\beta$, since $\theta_{B_\beta} = \id$.
Orders within disks are already identified by Lemma~\ref{lem:sphere-descent}.

\subsection{The four-point period and Hochschild boundaries}
We use $a,b,c,d,e$ to denote homogeneous elements of $B$ and also their positions in a planar tree.
We denote their contents by $\beta_a,\beta_b,\ldots$, respectively.
For four nonempty contents with sum $\alpha$,
we integrate the form of Lemma~\ref{lem:sphere-descent} in the above trivialization along the oriented associativity interval $((ab)c) \to (a(bc))$,
with fourth slot $e$.
In the coordinates $(a,b,c,e) = (0,t,1,\infty)$, this runs from $t=0$, with partition $ab\mid ce$, to $t=1$, with partition $bc\mid ea$.
We denote the resulting functional by $\xi(a,b,c;e)$.
Note that the entry after the semicolon is last in the planar order but first in the Hochschild chain, that is,
\[\xi(a,b,c;e) = \xi\bigl(e \otimes a \otimes b \otimes c\bigr).\]
Here a functional on $\Hom_K(\mathbf{1},U)$ is identified with the unique morphism $U\to \mathbf{1}$ in $K$ inducing it, by semisimplicity.
Equivalently, extend by precomposing with the Haar projection.
We set $\xi$ equal to zero on all other total multidegrees and whenever any slot has degree zero.

The following lemma relates this integral to the Hochschild boundary.
\begin{lemma}\label{lem:sphere-cocycle}
The functional $\xi$ satisfies
\begin{equation}\label{eq:cyclic-period}
\xi(b,c,d;a) = -\xi(a,b,c;d),
\end{equation}
and annihilates Hochschild boundaries, i.e.
$\xi\circ b_4 = 0$.
In chain order $(e,a,b,c,d)$ this means
\begin{equation}\label{eq:period-cocycle}
\xi(b,c,d;ea)-\xi(ab,c,d;e)+\xi(a,bc,d;e) -\xi(a,b,cd;e)+\xi(a,b,c;de) = 0.
\end{equation}
\end{lemma}
\begin{proof}
We first prove \eqref{eq:cyclic-period}.
On invariant tensors, moving the first factor $B_\beta$ past the other factors by the braiding gives the pivotal rotation composed with $\theta_{B_\beta}$ or its inverse according to the crossing,
as we see by bending the ribbon.
Since $\theta_{B_\beta}=\id$, this is the pivotal rotation, which for $J$ is the ordinary cyclic permutation.
The latter commutes with the Haar projection on the total tensor product: the iterated coproduct of the normalized integral of $J$ is cyclically invariant,
since the integral is the normalized regular character of $J^*$.
Cyclic comparisons thus extend to ordinary tensors, even though an arbitrary interchange need not be a $J$-map.
This rotation changes the initial slot of the cyclic presentation, carrying each disk along, without exchanging actual leaves.
A one-step rotation of the four slots interchanges the ends of the associativity interval.
This proves \eqref{eq:cyclic-period}.

We next prove \eqref{eq:period-cocycle}.
For five nonempty contents in cyclic order $a,b,c,d,e$, we use the coordinates $(a,b,c,d,e) = (0,u,v,1,\infty)$.
The closure of the chamber $0<u<v<1$ in $\overline M_{0,5}(\mathbb{R})$ is the pentagon obtained by separating the two triple collisions at $(0,0)$ and $(1,1)$.

On the $ab$-edge, degenerating the five-point sphere at $ab$ gives the same refined tree as attaching to the four-point sphere $ab,c,d,e$ a three-point component joining the disks $a,b$.
The pullbacks agree by compatibility of clutching, and \eqref{eq:slice-restriction} allows this specialized disk in place of any smooth one.
Both quotient maps from the original leaf block concatenate the lists and pass to braid coinvariants.
Since the map to the five disk quotients is onto,
the restriction of the one-form in our common trivialization is the four-point form precomposed with $B_{\beta_a}\otimes B_{\beta_b} \to B_{\beta_a+\beta_b}$.
The same argument applies to $bc,cd,de,ea$; for $ea$ start at $b$ by pivotal rotation, without reversing any annulus.

The two oriented paths in the pentagon are given as follows:
\begin{align*}
(((ab)c)d)&\longrightarrow ((a(bc))d) \longrightarrow (a((bc)d)) \longrightarrow (a(b(cd))), \\
(((ab)c)d)&\longrightarrow ((ab)(cd)) \longrightarrow (a(b(cd))).
\end{align*}
The fixed pairs are $de,bc,ea$ on the first path and $ab,cd$ on the second path.
For the last edge of the first path, we use the cyclic rotation.
On the open chamber, the closed form has a primitive which extends to each lifted corner by local exactness in the product root chart.
Thus, the difference between the endpoint values of a primitive is the same for the two paths; differentiability of a real $r$-th root at zero is not required.
Evaluating along both paths on the same constant element of $\Hom_K(\mathbf{1},U_1\cdots U_5)$ gives \eqref{eq:period-cocycle} on invariant tensors.

Precomposing with the Haar projection gives the same equality on the whole underlying space,
since the multiplications are $J$-linear and cyclic permutation commutes with the projections.
If one of $a,b,c,d$ equals the unit, adjacent terms cancel by normalization.
For $e=1$ the identity reduces to \eqref{eq:cyclic-period}.
This proves \eqref{eq:period-cocycle} in all degrees.
\end{proof}

\subsection{Vanishing on four-point strata}
As an application of Proposition~\ref{prop:sphere-hh} and Lemma~\ref{lem:sphere-cocycle}, we prove the following proposition.
\begin{proposition}\label{prop:sphere-four-point}
For every splitting of $\alpha$ into four nonempty contents and every choice of complementary disks,
the restriction of $\omega$ to the varying four-pointed sphere vanishes identically.
\end{proposition}
\begin{proof}
We first show that $\xi$ vanishes on $B\otimes R^{\otimes 3}$, where $e$ is in the first position.
Since the other three factors are invariant, the Haar projection replaces the first factor $B$ by $R$.
Four invariant factors give unit labels.
A trivial system on $\mathcal{X}_4$ has zero first cohomology, since the inertia is finite and the coarse space is $\mathbb{P}^1$.
The corresponding harmonic form therefore vanishes.
Here we use the flat inclusions of copies of $\mathbf{1}$ in each $B_\beta$; the resulting tensors need not span $\overline{\mathcal{H}}$.

By \eqref{eq:period-cocycle}, $\xi$ vanishes on Hochschild boundaries.
By \eqref{eq:hh-surjectivity}, every homology class of degree $\alpha$ has a representative in $B\otimes R^{\otimes 3}$.
Thus, $\xi$ vanishes on all cycles.
Since the component of degree $\alpha$ is finite-dimensional, by duality there exists a linear functional $\varphi$ of degree $\alpha$ on the space of $2$-chains such that,
with the same convention $\varphi(a,b;e) = \varphi(e\otimes a\otimes b)$, we have
\begin{equation}\label{eq:period-coboundary}
\xi(a,b,c;e) = [\varphi(b,c;ea)+\varphi(a,bc;e)] -[\varphi(ab,c;e)+\varphi(a,b;ce)].
\end{equation}
We may take $\varphi$ to be $J$-invariant.
Indeed, the Haar projections commute with the differentials: adjacent multiplication is equivariant,
and multiplication across the last and first positions uses a cyclic permutation, which commutes with the projections.

For fixed contents,
view both brackets in \eqref{eq:period-coboundary} as functionals on $\overline{\mathcal{H}}$ in the trivialization along the interval.
Each term in the first bracket factors through multiplication of $bc$ or $ea$ into an object of twist $1$.
Thus, the terminal inertia fixes this bracket.
Similarly the initial inertia fixes the second bracket by multiplication of $ab$ or $ce$.
We denote the second and first brackets by $P_0,P_1$, respectively, so $\xi = P_1-P_0$.
Base the inertia loops $\gamma_0,\gamma_1$ at the initial endpoint, using the associativity interval to reach the terminal endpoint.
For $T_i = T_{\gamma_i}$ we have
\[b(\gamma_0) = 0,\qquad b(\gamma_1) = (\id-T_1)\xi.\]
The isotropy loops themselves are constant in local charts, and the return path contributes $-T_1\xi$.
Since $T_iP_i = P_i$, the affine actions $A_{\gamma_i}$ have the common fixed point $-P_0$.

Peripheral loops about $0,1$ transported along this interval generate the fundamental group of the coarse punctured sphere.
Imposing the $r$-th power relations at $0,1,\infty$ gives $\pi_1(\mathcal{X}_4)$ up to marking rotations, which act trivially here.
The restricted class is zero, hence its canonical harmonic representative vanishes identically.
Pulling back along the disk quotients gives the assertion for the original form.
\end{proof}

\subsection{Restriction to the boundary}
We now prove the following theorem stated in Section~\ref{sec:sphere-rigidity}.
\begin{theorem}\label{thm:sphere-rigidity}
There exists a constant $c$ depending only on $M$ such that
\[H^1(\Gamma_\alpha[r],W_\alpha^*) = 0 \qquad(\alpha_i \geq c\text{ for all }i).\]
\end{theorem}
\begin{proof}
Let $c$ be sufficiently large so that \eqref{eq:hh-surjectivity} holds and $n\geq 5$ whenever $\alpha_i \geq c$ for all $i$.
Assume that $\alpha_i \geq c$ for all $i$.
Since the restriction to the ordered group is injective, it suffices to show that the class of $\omega$ on $\mathcal{X}_n$ is zero.

For $s\geq 5$, $\dim\mathcal{X}_s = s-3\geq 2$.
By Godfard~\cite[Corollary~5.5(3)]{godfard-rigidity},
restriction to the normalization of the full boundary is injective on $H^1$ with coefficients in any semisimple complex local system.
Each component of this normalization corresponds to a partition of the ordered markings into two sets of sizes $a-1,b-1$,
where $a,b\geq 3$ and $a+b=s+2$.
There is no branch exchange, since the markings are ordered.
The clutching map from $\mathcal{X}_a\times \mathcal{X}_b$ to that component is a $\mu_r$-gerbe.
Indeed, the two branch roots have prescribed tensor product, the smoothing root.
Locally we may choose the first root, which determines the second, and their automorphisms over the node are $(z,z^{-1})$, $z\in \mu_r$.
All other roots are unchanged.
Pullback is therefore injective on $H^1$ by Leray, since finite groups have no positive-degree cohomology over $\mathbb{C}$.

For each product, we fix a point of each factor represented by a trivalent tree.
It suffices to consider the two restrictions obtained by fixing one of these points at a time.
Suppose that the class vanishes on both slices. Then the canonical harmonic form restricts to zero on both of them.
By Lemma~\ref{lem:sphere-slice}, it vanishes on every slice in either direction.
Their tangent spaces span the tangent space of the product.
The pulled-back local systems remain semisimple, so we can repeat this argument on the smaller factors.
The three-point stack is a finite gerbe over a point, so its $H^1$ is zero.
Thus, we need only consider restrictions to stable trees with one four-valent vertex and all other vertices trivalent.
Removing the four-valent vertex partitions the original markings into four nonempty sets.
Ordering the leaves in each and using compatibility of clutching,
we obtain a slice on which $\omega$ vanishes by Proposition~\ref{prop:sphere-four-point}.
Therefore, \eqref{eq:sphere-vanishing} holds.
\end{proof}

\subsection{Algebraic units in genus zero}
As an application of Theorem~\ref{thm:sphere-rigidity}, we prove the following proposition.
Here we no longer assume that the multiplicities $\alpha_i$ are sufficiently large.
\begin{proposition}\label{thm:sphere-units}
Let $\alpha \in \mathbb{N}_0^I$ with $\sum_i\alpha_i \geq 3$.
Then all eigenvalues of the action of each element of $\Gamma_\alpha$ on $V_\alpha$ are algebraic units.
\end{proposition}
\begin{proof}
We first suppose that the multiplicities satisfy the assumption of Theorem~\ref{thm:sphere-rigidity}.
To apply arithmetic rigidity on a smooth quasiprojective scheme,
let $F\to M_{0,n}$ be the algebraic bundle of nonzero tangent frames at the $n$ ordered markings.
Put $P := \prod_i\mathfrak{S}_{\alpha_i}$ and
\[X = (F\times {\mathrm{SL}}_{n+1}(\mathbb{C}))/P,\]
where $P$ acts on the second factor by left multiplication via the permutation matrix with the one-dimensional sign representation adjoined.
This is a smooth connected quasiprojective variety.
The factor ${\mathrm{SL}}_{n+1}$ is simply connected,
so the cover and the framed marked moduli interpretation identify $\pi_1 X = \Gamma_\alpha$.
Equivalently, $X\to [F/P]$ is a bundle with simply connected fiber.

Semisimplicity on the ordered group implies semisimplicity on the colored group by averaging over the finite quotient.
Each irreducible constituent $W$ of $V_\alpha$ has determinant character of finite image,
since the ordered subgroup has finite index and is generated by finitely many twists and frame rotations of finite image.
Thus, the local system $E=\End_0 W$ of trace-zero endomorphisms is a direct summand of $W_\alpha^*$.

Let $j \colon X \hookrightarrow \bar X$ be a smooth compactification with simple normal crossing boundary.
At any boundary divisor a finite base change of a generic transverse curve lifts to the ordered cover.
By the properness of $\overline M_{0,n}$, we obtain a stable limit of the marked curves.
The monodromy on this cover is a product of powers of disjoint twists and rotations of marking frames.
Indeed, in local node smoothings with nonzero trivializations of the marking lines on the stable base,
each lifted frame differs from its trivialization by $t^a u(t)$,
with $t$ a local parameter, $a \in \mathbb{Z}$, and $u$ holomorphic and nonzero at $0$.
The special-linear factor contributes nothing.
Hence, the local monodromy of $W$ and $E$ is finite; commuting local generators at crossings have finite joint image.

By \cite[Theorem~1.1, Proposition~2.3 and Remark~2.4]{esnault-groechenig}, it remains to show that $H^1(\bar X,j_{!*}E) = 0$.
Since the local monodromy is finite, we have $j_{!*}E = j_*E$ in the unshifted convention.
By the Leray spectral sequence, this cohomology group injects into $H^1(X,E)$.
Its classes restrict to zero on sufficiently small punctured neighborhoods of every boundary point, as we see by looking at the stalks.

For a marking rotation, we multiply one frame by the parameter on $\mathbb{G}_m$ and take a small loop about zero.
For each partition into two sets of at least two markings,
we realize the Dehn twist about the vanishing cycle by a one-node smoothing in $\overline M_{0,n}$.
For this purpose, we take a transverse algebraic curve at a general point of the corresponding divisor and nonvanishing algebraic frames near that point.
The frames extend in the component charts of the plumbing, so the twist requires no extra marking rotation.
In each case, we keep the special-linear coordinate constant upstairs and project to $X$.
By properness the maps from the punctured curves extend to $\bar X$ at the missing points.
Thus, the class restricts trivially to these loops, even when the limit lies in $X$.
By the classification of labeled cut spheres, conjugation by mapping classes fixing each marking gives all twists for the same partition.
For a cocycle $b$ in the image and any twist or marking rotation $T$,
\[b(T)\in (T-\id)E,\qquad b(T^r) = (\id+T+\cdots+T^{r-1})b(T) = 0.\]
The same conclusion holds after any ramification degree $l$, since $b(T^{lr}) = l b(T^r)$.
The powers act trivially on the coefficients, so the cocycle descends to $\Gamma_\alpha[r]$.
Equation \eqref{eq:sphere-vanishing} now gives the asserted vanishing.

Thus, the representation on $W$ preserves a lattice over the ring of integers of a number field.
Applying this to an element and its inverse, we see that every eigenvalue is an algebraic unit.

Finally, we consider the case of arbitrary multiplicities.
We may take a representative of the mapping class which fixes a disjoint auxiliary disk pointwise.
In this disk, we add sufficiently many pairs $X_i,X_i^*$ so that the resulting multiplicities satisfy the assumption of Theorem~\ref{thm:sphere-rigidity}.
By semisimplicity, there exist maps $\mathbf{1} \to X_i\otimes X_i^*\to \mathbf{1}$ whose composite is $\id_{\mathbf{1}}$.
Since the representative is the identity on the disk, the original block is a direct summand for this operator.
Therefore, the assertion follows from the first case.
\end{proof}

\section{Integral trace pairings in the center}\label{sec:trace-center}
By Lemma~\ref{lem:reduce-field}, we may assume that $H$ is defined over $\overline{\mathbb{Q}}$.
Let $p$ be a prime number.
We extend scalars to $\overline{\mathbb{Q}}_p$ by a fixed embedding and normalize the valuation $\nu$ by $\nu(p)=1$.
As usual, we put $\nu(0) = +\infty$.
Put
\[N = \dim H,\quad C = \Rep(H),\quad \mathcal{K} = Z(C) = \Rep(D(H)).\]
The category $M$ of Section~\ref{sec:sphere-rigidity} and $\mathcal{K}$ are obtained from the same category over $\overline{\mathbb{Q}}$ by extension of scalars.
We fix a complete set of representatives of the isomorphism classes of simple objects of $\mathcal{K}$.
By a \emph{word}, we mean a specified tensor product of these representatives, including the empty product $\mathbf{1}$.
For each ordered pair of words $X,Y$, we take a separate copy of $\Hom_{\mathcal{K}}(X,Y)$.
We use the usual spherical structure, so that the trace is the ordinary trace.

As a consequence of Proposition~\ref{thm:sphere-units}, we have the following lemma.
\begin{lemma}\label{lem:colored-links}
For every oriented framed link $J$ in $S^3$ colored by objects of $\mathcal{K}$, the unnormalized ribbon value satisfies
\begin{equation}\label{eq:link-integrality}
\nu\langle J\rangle\geq 0, \qquad \langle\emptyset\rangle = 1.
\end{equation}
\end{lemma}
\begin{proof}
Let $i$ be a simple object and let $W$ be a word.
Under the isomorphism
\[\Hom_{\mathcal{K}}(i,W) \longrightarrow \Hom_{\mathcal{K}}(\mathbf{1},Wi^*);\; f \longmapsto (f\otimes \id_{i^*})\circ \coev_i,\]
the action of a pure braid on $\Hom_{\mathcal{K}}(i,W)$ is the action on the corresponding sphere fixing the additional marking with label $i^*$.
If necessary, we add copies of the unit object.
Since the matrices are defined over $\overline{\mathbb{Q}}$, their eigenvalues are units at $\nu$ by Proposition~\ref{thm:sphere-units}.

By additivity, we may assume that the colors are simple.
By Alexander's theorem~\cite[Theorem~2.3]{kassel-turaev}, we may write the oriented link as the closure of a braid $\beta$.
We give each strand the color of the corresponding component.
Then $\beta$ preserves the word $W$ of labels, and some power of $\beta$ is pure.
Hence, the eigenvalues of $\beta$ on each simple multiplicity space are integral.
A change of framing only contributes a product of twist scalars.
Thus, up to multiplication by these units, the value of the closure is
\[\Tr_{\mathcal{K}}(\beta) = \sum_i d_i\operatorname{tr} (\beta_*|_{\Hom_{\mathcal{K}}(i,W)}),\]
by ribbon closure and semisimplicity.
Here $d_i$ are ordinary positive integers.
\end{proof}

\subsection{Contractions of tensors}
We consider the following tensors, which we call the \emph{structural tensors}:
\begin{itemize}
    \item the identities, the duality isomorphisms of Hom spaces (bending a strand), the coevaluations and the evaluations (cups and caps),
    \item the unit constraints, the associativity isomorphisms and the crossings of both signs,
    \item the composition and the tensor product of morphisms.
\end{itemize}
Each has one output, possibly $\End_{\mathcal{K}}(\mathbf{1})$.
We also consider the pairing
\[P\colon \Hom_{\mathcal{K}}(X,Y)\times \Hom_{\mathcal{K}}(Y,X) \longrightarrow \overline{\mathbb{Q}}_p ;\; (f,g) \longmapsto \Tr_X(g\circ f)\]
with no output and the tensor with two outputs
\begin{equation}\label{eq:inverse-pairing}
N^2P^{-1},
\end{equation}
where $P^{-1}$ is the inverse tensor of the perfect pairing.
A \emph{complete contraction} of copies of these tensors is obtained as follows.
We take finitely many copies and pair each output with an input indexed by the same ordered pair of words, using every input exactly once.
The corresponding graph has one vertex for each occurrence of a tensor and one edge for each such pair.
We do not use any additional morphisms (coupons in the ribbon diagrams).

We prove the following lemma.
\begin{lemma}\label{lem:full-contractions}
Every complete contraction of copies of these tensors is integral at $\nu$.
\end{lemma}
\begin{proof}
By the trace pairing, we identify the dual of $\Hom_{\mathcal{K}}(X,Y)$ with $\Hom_{\mathcal{K}}(Y,X)$.
Pairing the output of each structural operation with a morphism gives a closed ribbon diagram with one coupon position
for each input and output.
Pairing the two outputs of $P^{-1}$ with two morphisms gives the trace pairing of these morphisms.
By duality, we identify opposite positions with a column $\mathbf{1}\to Z$ and a row $Z\to \mathbf{1}$ so that their composition is $P$. Here we can take $Z=X^*Y$.
Here we retain all label orientations and the actual duals in reversed order, also on self-dual labels.
A contraction sums over dual bases of columns $u_j\colon \mathbf{1} \to Z$ and rows $v_j\colon Z \to \mathbf{1}$,
with $v_j \circ u_k = \delta_{jk}\id_{\mathbf{1}}$.

For each connected component, we first join the paired positions along a spanning tree.
Between distinct diagrams, we simply connect the corresponding bundles of ribbons, which we call \emph{cables}.
Indeed, after the other morphisms are fixed, the complement on each side is itself an invariant column or row,
and the sum over a dual basis acts identically there.
Each remaining pair in the combined diagram is joined by a cable carrying the projector $\Pi_Z$ to the full unit-isotypic part,
not the identity on $Z$.
In fact, we have $\Pi_Z = \sum_j u_j\circ v_j$.
By retracting the columns and rows along the cable to their original positions, we obtain the required contraction.
The connecting unit strand is invisible; naturality with the unit permits the cable to pass in front of the rest of the diagram.
Here the local framings are taken to agree.
The construction can be applied to the pairs successively.

We explain our convention on duality for the chosen representatives.
For a non-self-dual pair, we use an actual dual and the pivotal identification with the bidual.
For a self-dual simple object, we choose an invariant nondegenerate bilinear form $B$.
Since the transpose of $B$ is invariant by involutivity, we have $B^{\mathsf{t}} = \pm B$ by simplicity.
Orienting each resulting circle and transporting this identification along its strands by naturality therefore leaves the genuine ribbon cups and caps,
at most with signs when their sides are exchanged.
No freely chosen change of basis is being inserted as a coupon on a closed strand.

Let $S$ denote the unnormalized Hopf-link matrix, where $0$ corresponds to $\mathbf{1}$.
Then $S_{0i} = d_i$ and $S^2 = N^2(\delta_{i,j^*})_{ij}$.
We denote by $M_i(Z)$ the endomorphism given by a zero-framed meridian colored by $i$ about the whole cable.
Since this endomorphism acts on a simple object $j$ by $S_{ij}/d_j$, we have
\[\Pi_Z = N^{-2}\sum_i d_i M_i(Z).\]
The scalar identity follows by taking row zero of $S^2$, and then by naturality and semisimplicity.
Reversing the meridian reindexes dual labels.
The empty cable is included.
For the closure, meridian and matrix conventions see~\cite[Fig.~3 and (1)]{hansen}.

Let $l,t$ be the numbers of vertices with respectively two and zero outputs,
and $b$ the first Betti number of the connected contraction multigraph.
Counting its edges by outputs gives $b=1+l-t$.
After expanding the $b$ meridians only coupon-free links remain.
By Lemma~\ref{lem:colored-links} and the factors from \eqref{eq:inverse-pairing} the valuation is at least
\begin{equation}\label{eq:contraction-bound}
(2l-2b)\nu N = 2(t-1)\nu N.
\end{equation}
In particular the lower bound $-2\nu N$ is independent of the graph.

If $t\geq 1$, the assertion follows from this estimate.
In particular, this is the case for a tree since $t=l+1$.

Suppose that $b\geq 1$.
Cutting an edge whose removal leaves the graph connected, we obtain a diagram representing an endomorphism $T$ of one vector space.
Here we retain the scalars attached to the vertices.
The original contraction is $\operatorname{tr}(T)$.
Closing $m$ copies cyclically gives a connected contraction of first Betti number $1+m(b-1)$ with $ml$ two-output and $mt$ zero-output vertices.
Thus $\nu\operatorname{tr}(T^m)\geq -2\nu N$ independently of $m$, also when $b=1$.
Let $\lambda_j$ be the distinct nonzero eigenvalues of $T$ and let $n_j$ be their multiplicities.
By inverting the fixed Vandermonde matrix on consecutive powers,
we see that $\nu(n_j\lambda_j^m)$ is bounded below independently of $m$ for each $j$.
Therefore, $\nu\lambda_j \geq 0$, which proves the assertion in the connected case.
The general case follows by taking the product over the connected components.
\end{proof}

\subsection{Lattices for a finite system}
To pass from complete contractions to lattices, we use the following lemma.
\begin{lemma}\label{lem:finite-lattice}
Let $\Bbbk$ be a finite extension of $\mathbb{Q}_p$ with valuation ring $\mathcal{O}$ and let $V_i$ be finite-dimensional $\Bbbk$-vector spaces.
Suppose that a finite tuple of tensors in tensor products of the $V_i$ and their duals has integral values under every complete contraction of copies of these tensors.
Here we allow repetitions and pair only $V_i$ with $V_i^*$ for the same $i$.
Then, after a finite extension, there exist full lattices in the $V_i$
such that every tensor of the tuple belongs to the corresponding tensor lattice.
\end{lemma}
\begin{proof}
We choose coordinates and put $G := \prod_i\operatorname{GL}(V_i)$ with its split $\mathcal{O}$-model.
Let $x$ be the given tuple in the direct sum of the tensor spaces.

We first show that every integral multilinear invariant is an $\mathcal{O}$-linear combination of contractions.
To show this, we restrict each argument to a summand.
By invariance under scalar matrices, the numbers of occurrences of $V_i$ and $V_i^*$ must agree for every $i$ in a nonzero restriction.
For a space of rank $d$ occurring $n$ times with its dual,
reordering and dualizing gives the commutant of $\operatorname{GL}_d$ on $(\Bbbk^d)^{\otimes n}$.
In characteristic zero this is spanned by permutation operators $P_\sigma$ by Schur--Weyl duality.
We show that every matrix in this span with entries in $\mathcal{O}$ is an $\mathcal{O}$-linear combination of the $P_\sigma$.

It suffices to consider the permutations without a decreasing subsequence of length $d+1$.
Suppose $\sigma$ has such a subsequence on positions $I$. Then
\[P_\sigma\sum_{\tau\in \mathfrak{S}_I} \operatorname{sgn}(\tau)P_\tau = 0\]
by antisymmetrization.
Since every other term in this relation is lexicographically smaller than $\sigma$,
by induction each permutation operator is an integral linear combination of the operators for the retained permutations.
For a permutation $\sigma$ without such a subsequence, let $c_i$ be the maximum length of a decreasing subsequence ending there.
These are letters between $1$ and $d$, and $\sigma$ is increasing on each color class.
Consider the matrix entry with input multi-index $c = (c_1,\ldots,c_n)$ and output multi-index $b$ given by $b_{\sigma(i)} = c_i$.
Its value on $P_\tau$ is one precisely if $\tau$ sends each color class onto its assigned target subset.
The lexicographically first such permutation is $\sigma$.
Hence, these entries on the retained permutations form an upper unitriangular integer matrix.
Integral matrices in the span have integral coefficients by back-substitution.
Taking the tensor product over all $i$ gives precisely the matching complete contractions.
Spaces of rank zero may be discarded.

Next, we show that $f(x)$ is integral for every invariant polynomial $f$ over $\mathcal{O}$.
Note that we do not assume that the invariants are generated by contractions over $\mathcal{O}$.
We may assume that $f$ is homogeneous.
In characteristic zero, we polarize $f^m$ to the symmetric multilinear form with diagonal $f^m$.
Its denominators divide multinomial coefficients of total degree $m\deg f$ with a fixed number of entries, the number of coordinates.
Their valuations are $O(\log(m+1))$ by the digit-sum formula.
Thus, by the multilinear case, we have $m\nu(f(x))\geq -O(\log(m+1))$.
Therefore, $f(x)$ is integral.

Let $Z$ be the schematic closure of the generic orbit in the affine tensor space over $\mathcal{O}$.
It is $G$-stable: the defining ideal is stable on the generic fiber and $\mathcal{O}[G]\otimes_{\mathcal{O}} \mathcal{O}[Z]$ is torsion-free.
If $Z$ had empty special fiber, the inverse of a uniformizer would be a regular invariant on $Z$.
Power reductivity for split reductive group schemes lifts some positive power of this invariant to an integral invariant on the ambient space~\cite[Proposition~6 and Theorem~12]{franjou-kallen}.
This contradicts the integrality just proved.

Finally, the generic orbit contains a dense open subset of its closure.
At a closed point of the special fiber, we choose a nonzero element of the uniformizer ideal whose principal open is contained in the generic orbit,
and complete it to a system of parameters in the local domain of $Z$.
A minimal prime over the other parameters avoids the first by the height theorem,
and the quotient has dimension one by the principal ideal theorem.
The dimension formula for this finite-type scheme over an excellent DVR gives a fraction field finite over $\Bbbk$,
as the chosen point has finite residue degree.
By normalizing this one-dimensional domain and localizing at a maximal ideal over the chosen point, we obtain an integral point.
This point is generically $g\cdot x$ for some $g\in G$ after a further finite extension.
Pulling back the coordinate lattices by $g$ gives the claim.
\end{proof}

By Lemmas~\ref{lem:full-contractions} and~\ref{lem:finite-lattice}, we obtain lattices for each finite tuple of the above tensors.
To see this, we first adjoin the finitely many coordinates involved, so that the tuple is defined over a finite extension of $\mathbb{Q}_p$.
We may then take the resulting lattices over the valuation ring of $\overline{\mathbb{Q}}_p$.

We use the following convention on norms.
By an \emph{additive norm}, we mean a function $r$ satisfying
\begin{gather*}
r(ax) = \nu(a)+r(x),\qquad r(x+y)\geq \min(r(x),r(y)), \\
r(x) = +\infty\iff x = 0.
\end{gather*}
On a fixed finite-dimensional space,
we require that the difference between $r$ and the minimum of the coordinate valuations in any basis be bounded.
We say that a multilinear operation is \emph{integral} if the value of the output is at least the sum of the values of the inputs.
A lattice basis defines an additive norm by taking the minimum of the coordinate valuations.
More generally, a basis is called \emph{orthonormal} if the norm is given in this way.
The \emph{projective tensor norm} $r_1\otimes_{\mathrm{pr}}r_2$ is the supremum,
over expressions as a sum of pure tensors, of the minimum of the sums of factor values.
In orthonormal bases it is simply the minimum coordinate valuation in their tensor basis.
The quotient norm is the supremum over lifts; the dual norm is $r^\vee(\varphi) = \inf_{x\neq 0}(\nu\varphi(x)-r(x))$.

\subsection{Simultaneous norms on morphism spaces}

We now show that we can choose norms simultaneously on all the morphism spaces.
It suffices to do this over an extension of the original valued field,
since neither the dimensions nor the final inequality change under extension of scalars.
\begin{lemma}\label{lem:all-norms}
Suppose that for each finite subsystem over $\Bbbk=\overline{\mathbb{Q}}_p$,
there exist bases in which the structural tensors, the trace pairing $P$ and $N^2P^{-1}$ are integral.
Then there exist an algebraically closed,
spherically complete valued extension $L$ of $\Bbbk$ with value group $\mathbb{R}$ and additive norms $r$ on all the morphism spaces over $L$
such that the structural maps are integral and
\begin{equation}\label{eq:central-trace-gap}
0\leq r^\#-r\leq 2\nu N.
\end{equation}
Here $r^\#(x) = \inf_{0\neq y \colon Y \to X}(\nu\Tr(y\circ x)-r(y))$ for $0\neq x \colon X \to Y$.
\end{lemma}
\begin{proof}
For each finite system, the two inequalities follow by applying the pairing and its scaled inverse in lattice bases.

We first construct the field $L$.
We exhaust the countable family of operations by an increasing sequence of finite systems.
In particular, we include the compositions and tensor products needed to evaluate each fixed trivalent tree.
Its basis morphisms are not part of the input tuple.
Let $\mathcal{U}$ be a nonprincipal ultrafilter on the positive integers.
Consider the map $\lambda \colon \Bbbk^{\mathbb{N}} \to [-\infty,+\infty] ;\; (x_j)_j \mapsto \lim_{\mathcal{U}}\nu(x_j)$ and put
\[L := \{x\mid \lambda(x)>-\infty\}/\{x\mid \lambda(x) = +\infty\}.\]
The numerator is a ring and the denominator an ideal.
Every nonzero class has finite real valuation and is invertible by termwise inversion on a set in $\mathcal{U}$.
Constant sequences embed $\Bbbk$ with its valuation, so the characteristic remains zero.
Density of rational values gives the full real value group.
A monic polynomial over $L$ lifts to a sequence of monic polynomials over $\Bbbk$.
Their roots have valuations bounded below on a set in $\mathcal{U}$, by dominance of the leading term at smaller valuations.
Factoring termwise therefore gives a full factorization over $L$.

We show that $L$ is spherically complete.
Since the valuation is real-valued, every nested family of closed balls has a countable cofinal subfamily.
For a descending sequence of closed balls with centers $x_i$ and valuation bounds $t_i$, we choose representatives $x_{i,j}$.
Let $m(j)\leq j$ be maximal such that $\nu(x_{i,j}-x_{h,j})\geq t_i-1/m(j)$ whenever $i\leq h\leq m(j)$.
Then $m(j) \to_{\mathcal{U}}\infty$, and the class of $x_{m(j),j}$ lies in all the balls, being bounded already by the first one.
Every finite-dimensional additive norm over $L$ therefore has an orthonormal basis: a subspace with an orthonormal basis is spherically complete coordinatewise,
so a best approximation to a new vector exists by nested balls.
Subtracting this best approximation and using the full value group, we obtain an additional basis vector of norm zero.
Thus, the infimum defining a dual norm is attained and linear functionals on subspaces extend with the same dual norm.

We next choose bases for the morphism spaces.
For each finite system and each triple of simple objects $a,b,c$, including the unit object,
we take a lattice basis $u_i\colon c \to ab$ of $T_{ab}^c := \Hom_{\mathcal{K}}(c,ab)$.
The composition-dual projections $p_i\colon ab \to c$, determined by $p_i \circ u_j = \delta_{ij}\id_c$,
have values at least $\nu d_c-2\nu N$ by the finite version of \eqref{eq:central-trace-gap}.
Hence, the entries of all associativity, braiding and unit constraint matrices and their inverses in these varying bases have uniformly bounded denominators: each is a composite of a fixed number of trivalent inclusions,
projections and integral structural operations.
Each identity $\id_a$ has norm zero by integrality and superadditivity under composition.
The coefficients of the cups and caps in their one-dimensional Hom spaces are likewise bounded: each coevaluation followed by the corresponding opposite evaluation gives $d_a\neq 0$ on the label $a$.

We show that taking the limits of the structure constants does not change the fusion category.
We regard the associativity isomorphisms, the braidings, the two unit constraints,
their inverses and the chosen coevaluations and evaluations on simple objects as a point of an affine space on
which $\prod_{a,b,c}\operatorname{GL}(T_{ab}^c)$ acts.
Here we omit the zero spaces.
Its orbit over $\Bbbk$ is closed.
Note that coherence, invertibility and both duality triangles are polynomial conditions.
They persist on the closure, so every point is again a rigid braided fusion structure.
Its stabilizer consists of braided tensor structures on the identity additive functor preserving the displayed dualities,
with unit comparison fixed.
There are only finitely many classes up to tensor isomorphism by \cite[Theorem~2.31]{eno-fusion}.
Within a class, changes of identification on simples are scalars $z_a$ with $z_1=1$, acting on the trivalent spaces by $z_a z_b/z_c$.
Preserving the nonzero cups and caps imposes exactly $z_a z_{a^*} = 1$.
For an element in the kernel, $z_a^m$ is the scalar of each simple constituent of $a^m$.
Since there are only finitely many simple objects up to isomorphism, 
the same constituent occurs for two different powers with bounded exponents.
Hence, the order of each scalar is bounded.
Thus, the dimension of the stabilizer is constant on the closure, so there is no proper boundary orbit.

The limiting structural tuple lies in this orbit over $L$: all defining polynomials vanish termwise,
and the surjective orbit map onto its closed image stays surjective after base change, with $L$ algebraically closed.
The twist scalars are unchanged and the tuple includes the evaluations and coevaluations on simple objects.
The resulting equivalence is ribbon.
No estimate on this fixed equivalence is needed.

Finally, we construct the norms on the morphism spaces.
On each fixed Hom space, we use the matrix units obtained by composing the inclusions and projections along a fixed binary tree.
The norms of these basis vectors and their trace-duals are bounded below independently of the subsequent finite systems,
with a constant allowed to depend on the word: there are only finitely many trivalent steps for that word and division by a simple dimension for the dual trace basis.
Consequently, both changes of coordinates between this tree basis and a lattice basis have entries bounded below in valuation.
One direction follows from the norms of the tree vectors; the other uses the integral trace against the trace-dual tree vectors.
The limiting matrices are inverse over $L$.
In that limiting lattice basis take the minimum of the coordinate valuations.

The limiting trivalent data determine each fixed operation in tree coordinates by finite composition.
Separately, let $C_W$ take tree coordinates to lattice coordinates on a Hom space $W$.
For each operation $A$ we have, both before and after passage to the limit,
\[A^{\mathrm{lat}} = \left(\bigotimes_{\mathrm{outputs}}C_W\right)A^{\mathrm{tree}} \left(\bigotimes_{\mathrm{inputs}}C_W^{-1}\right).\]
Since the entries on the left-hand side are eventually integral, they are integral in the limit.
By transporting this system along the fixed ribbon equivalence to $\mathcal{K}$ over $L$,
we obtain \eqref{eq:central-trace-gap} for all words.
For a map $f = (f_{ij})$ between finite direct sums of words, we put $r(f) := \min_{i,j}r(f_{ij})$.
\end{proof}

\section{Norms after forgetting the central structure}\label{sec:all-maps}

\subsection{Coordinate norms and tensor powers}
In this section, let $C$ be the representation category of a finite-dimensional semisimple Hopf algebra over $L$.
Let $\mathcal{K}$ be a braided fusion category and let $F \colon \mathcal{K} \to C$ be a dominant spherical central functor.
Recall that a central functor gives isomorphisms $c_{X,Y} \colon F(X)Y \to YF(X)$ natural in $Y$ for all morphisms in $C$,
where $c_{X,F(Z)}$ is induced by the braiding of $\mathcal{K}$.
The dominance of $F$ means that every object of $C$ is a direct summand of $F(X)$ for some $X$.

In what follows, we also allow finite direct sums of words in $\mathcal{K}$.
For each such $X$, we consider $FX$ together with the choice of $X$.
For $FX,FY$, we use the whole space $\Hom_C(FX,FY)$, not only the image of $F$.
For a norm $s$ on these spaces and $0\neq f \colon FX \to FY$, put
\[s^\#(f) := \inf_{0\neq g\in \Hom_C(FY,FX)} \bigl(\nu\Tr(g\circ f)-s(g)\bigr).\]
We omit structural isomorphisms and use the ordinary trace.

We show that norms satisfying the following conditions give rise to norms on the morphism spaces in $C$.
\begin{lemma}\label{lem:all-maps}
Suppose that we are given additive norms $r$ on the morphism spaces between words in $\mathcal{K}$.
We extend them to finite direct sums by $r((f_{ij})) := \min_{i,j}r(f_{ij})$.
Suppose that the following conditions are satisfied:
\begin{itemize}
    \item The identities, the structural isomorphisms and their inverses, the coevaluations and the evaluations are integral.
    \item The norms are superadditive with respect to composition and tensor product.
    \item $0\leq r^\#-r\leq c_0<\infty$ uniformly.
\end{itemize}
Then there exist additive non-Archimedean norms $s$ on the spaces $\Hom_C(FX,FY)$ such that
\begin{equation}\label{eq:norm-estimates}
\begin{gathered}
    s(F(a))\geq r(a),\qquad s(g\circ f)\geq s(g)+s(f), \\
    s(f \otimes h) = s(f)+s(h),\qquad s(\id_{\mathbf{1}}) = 0, \\
    0\leq s^\#-s\leq c<\infty\quad\text{uniformly on nonzero maps}.
\end{gathered}
\end{equation}
\end{lemma}
\begin{proof}
Note that we do not need an explicit bound for $c$.
The equality for tensor products concerns two individual maps.
It does not mean that the norm of a sum is given by the projective tensor norm.

For a word $W$ and a simple object $i$,
we take an $r$-orthonormal basis of columns $u\colon i\to W$ and the composition-dual rows $p_u\colon W\to i$.
Then $\sum_u u\circ p_u = \id_W$, where the sum is taken over all labels and columns.
Since $r^\#(p_u) = \nu d_i$, where $d_i = \dim F(i)$, the rows have $r$-values bounded below independently of $W$.
For direct sums we combine these decompositions.
We fix a basis of each of the finitely many spaces $\Hom_C(F(i),F(j))$.
For a morphism $f$, let $b(f)$ denote the minimum of the coordinate valuations of the blocks $F(p_{u'})\circ f\circ F(u)$, where $b(0) = +\infty$.
We define $b^\#$ in the same way as $s^\#$.
We claim that there exists a constant $C_0\geq 0$ independent of the words such that
\begin{align*}
b(g\circ f)    &\geq b(g)+b(f)-C_0, & b(F(a))         &\geq r(a)-C_0, \\
b(f \otimes h) &\geq b(f)+b(h)-C_0, & |b^\#(f)-b(f)| &\leq C_0 \quad(f\neq 0).
\end{align*}
For the first inequality, note that composition involves only finitely many fixed operations on blocks.
By the ultrametric inequality, the bound is independent of the number of summands.
For a morphism $F(a)$, the corresponding blocks of $a$ are scalar maps between simple objects.
Thus, the second inequality follows from the estimates for the columns and rows.
The trace pairing in these coordinates is a direct sum over opposite blocks of fixed perfect trace pairings for $F(i),F(j)$ with $i,j$ simple in $\mathcal{K}$.
One opposite block suffices to test a minimizing entry by its fixed dual coordinate.
Finally, we tensor the decompositions of $W,W'$ and decompose each $ij$ using fixed bases of the spaces $\Hom_{\mathcal{K}}(k,ij)$ for simple $k$.
All inclusions and projections have $r$-values bounded below uniformly.
Thus, both changes of coordinates to and from the chosen decomposition of $WW'$ have coefficients of uniformly bounded denominator,
by composing the projections and inclusions.
In the tensor product decomposition only finitely many block operations occur.
Therefore, the remaining estimate also holds.

We now define the norms $s$.
For a morphism $f$, we denote by $f^{\otimes m}$ its ordered tensor power and put
\[s(f) := \lim_{m \to \infty} \frac{b(f^{\otimes m})}{m}.\]
If $f\neq 0$, the limit exists by superadditivity after subtracting $C_0$.
It is finite.
Indeed, for any morphism $g$ in the opposite direction with nonzero trace pairing, we have
\[b(f^{\otimes m})+b(g^{\otimes m}) \leq m\nu\Tr(g\circ f)+C_0.\]
Taking the limits, we have $s(f)+s(g)\leq \nu\Tr(g\circ f)$.
Since $s(g)\geq b(g)-C_0$, by taking the infimum over $g$, we obtain $b-C_0\leq s\leq b^\#+C_0$ uniformly.
Homogeneity, $s(\id_{\mathbf{1}}) = 0$, the inequality for $F(a)$ and superadditivity with respect to composition follow by taking tensor powers.
Moreover, taking a subsequence, we have $s(f^{\otimes l}) = l s(f)$.

Next, we show how to change the order of the factors.
Note that the half-braiding need not be natural in the first variable for arbitrary morphisms in $C$.
We denote by $\widetilde{\coev}_X \colon \mathbf{1} \to X^*X$ the right coevaluation.
We use the duality isomorphism
\[\Hom_C(FX,FY) \longrightarrow \Hom_C(\mathbf{1},F(X^*Y)) ;\; f \longmapsto \widehat f := (\id_{X^*}\otimes f)\circ \widetilde{\coev}_X,\]
where we omit $F$ on the structural maps.
For $g\colon FZ\to FT$, by naturality in the second variable, we have
\[\widehat{f \otimes g} = (\id_{Z^*} \otimes c_{T,F(X^*Y)})\circ (\widehat g \otimes \widehat f) = (\id_{Z^*} \otimes \widehat f\otimes \id_T)\circ \widehat g.\]
For $u \colon \mathbf{1} \to FU$ and $v \colon \mathbf{1} \to FV$ we likewise have $c_{U,FV}\circ (u\otimes v) = v\otimes u$.
Thus a braid in $\mathcal{K}$, after applying $F$,
carries $\widehat{f_1\otimes \cdots\otimes f_m}$ to the tensor product of the $\widehat f_i$ in any prescribed order.
The braid and its inverse have nonnegative $r$-values.
By the coordinate estimates, the above duality isomorphism on the whole product,
its inverse and composition with the braid each change $b$ by at most a fixed constant.
Reordering therefore changes $b$ by only $O(1)$, independently of the length of the braid.

Applying the definition of $b^\#$ to tensor products of morphisms in the opposite direction, we have
\[b(f \otimes h)\leq b^\#(f \otimes h)+C_0 \leq b^\#(f)+b^\#(h)+2C_0\leq b(f)+b(h)+4C_0.\]
Thus $b(f\otimes h) = b(f)+b(h)+O(1)$ for nonzero maps.
Since $b(f^{\otimes j}) = j s(f)+O(1)$ uniformly, grouping factors in $(f\otimes h)^{\otimes m}$ and dividing by $m$ gives tensor additivity.
Likewise, every term in $(f+g)^{\otimes m}$ with $j$ copies of $f$ has value $j s(f)+(m-j)s(g)+O(1)$ under $b$, uniformly in $j,m$.
This proves the ultrametric inequality for $s$.
Since the inclusions and projections for direct sums are integral, we have $s((f_{ij})) = \min_{i,j}s(f_{ij})$.
The duality isomorphisms and the braids are isometries.
By the trace inequality, $s^\#\geq s$.
The other bound in \eqref{eq:norm-estimates} follows from the uniform bounds on $s-b$ and $b^\#-b$.
\end{proof}

\subsection{Lifting a scalar endomorphism}\label{sec:flag-lift}
In this subsection, we retain the assumptions of Lemma~\ref{lem:all-maps} and fix norms $s$ as in that lemma.
We write $C = \Rep(H)$.
For simplicity, we write $X$ for $FX$ and call it a word, retaining the choice of the direct sum of tensor products in $\mathcal{K}$.
Thus, for a word $Z$, the map $c_{Z,W} \colon ZW \to WZ$ is natural in $W$ for arbitrary morphisms in $C$.

We prove the following lemma.
Note that the object $B$ in the lemma need not be a word.
\begin{lemma}\label{lem:trace-lift}
Let $q \colon P \to B\neq 0$ be an epimorphism in $C$ from a word $P$.
Put
\begin{gather*}
K := \Ker q,\quad S := \Image (q^*)\subset P^*,\quad X := PP^*, \\
T := \{z\in PS \mid (q\otimes \id_{P^*})(z) = a(\id_B\otimes q^*)(\coev_B(1)) \text{ for some }a\in L\}.
\end{gather*}
Since $B\neq 0$ and $q^*$ is injective, $a$ is uniquely determined by $z$. We put $\ell(z) := a$.
Thus, $T$ is a subobject in $C$ and $\ell \colon T \to \mathbf{1}$ is a morphism in $C$.
Then for any $\epsilon>0$, there exist a word $Y$ and a morphism $t\colon Y\to X$ with image contained in $T$ such that
\begin{equation}\label{eq:scalar-lift}
s(\ell\circ \bar t)<s(t)+\epsilon.
\end{equation}
Here $\bar t\colon Y \to T$ is the map induced by $t$.
Note that $s(t)$ is computed in $\Hom_C(Y,X)$, not on maps into $T$.
\end{lemma}
\begin{proof}
Suppose that \eqref{eq:scalar-lift} fails.
Then there exists $\delta>0$ such that $s(\ell\circ \bar t)\geq s(t)+\delta$ for all such maps.
By applying $\ell$ to $n$ factors and using a single projection,
we will obtain a lower bound $n\delta-c$ for a difference of determinant norms divided by the dimension.
On the other hand, by comparing two orders of restriction and passage to quotients,
we will obtain an upper bound tending to zero for fixed $n$.

We first give two estimates which are independent of the words.
Let $u \colon G \to H_{\mathrm{reg}}$ be an epimorphism from a word $G$ to the left regular module and let $i$ be a section of $u$.
For a word $W$ and $x\in W$, consider the map $f_x\colon H_{\mathrm{reg}} \to W;\; h\mapsto hx$.
We define a norm on the underlying vector space of $W$ by $\alpha_W(x) := s(f_x\circ u)$.
Then $\alpha_V(f(x))\geq \alpha_U(x)+s(f)$ for $f\colon U\to V$.
For any words $U,V$, we have
\begin{equation}\label{eq:tensor-comparison}
|\alpha_{UV}-\alpha_U \otimes_{\mathrm{pr}}\alpha_V|\leq C_0
\end{equation}
pointwise off zero, with $C_0$ independent of $U,V$.
The lower bound follows on pure tensors from the fixed map $(i\otimes i)\circ \Delta\circ u$, then on sums by the projective tensor norm.
For the upper bound, let $R_z\colon H \to H ;\; h \mapsto hz$ be right multiplication by $z\in H$ and put $\lambda(z) := \Tr_H(R_z)$.
By the nondegeneracy of the trace pairing, there exists a $C$-map $D\colon GG\to G$ such that $\Tr_G(D\circ f_w\circ u) = (\lambda\otimes \lambda)((u\otimes u)w)$ for every $w\in GG$.
For $\varphi\in U^*$, we write $\varphi(x) = \Tr_G(g\circ f_x\circ u) = \lambda(u(g(x)))$ with $g\colon U\to G$ of $s$-value at least $\alpha_U^\vee(\varphi)-c$.
To do this, we extend the functional
\[\{f_x\circ u\mid x\in U\} \longrightarrow L ;\; f_x\circ u \longmapsto \varphi(x)\]
to $\Hom_C(G,U)$ without changing its dual norm,
as in the proof of Lemma~\ref{lem:all-norms}, and use $s^\#-s\leq c$ in \eqref{eq:norm-estimates}.
Similarly, we take $h\colon V\to G$ for $\psi\in V^*$.
Then $(\varphi\otimes \psi)(w) = \Tr_G(D\circ (g\otimes h)\circ f_w\circ u)$.
The trace inequality and duality of projective norms in finite dimension give the upper bound,
as one sees by testing on dual orthonormal bases.

We next show that for every subobject $U$ of a word $W$ in $C$, there exists an idempotent $e\in \End_C(W)$ with image $U$ and $s(e)\geq -c$.
For each simple object $J$, we take an epimorphism $u_J\colon G_J \to J$ from a word $G_J$.
In the subspace of $\Hom_C(G_J,W)$ consisting of $x\circ u_J$ with $x \colon J \to U\subset W$,
we take an orthonormal basis $x_a\circ u_J$ for the restriction of $s$.
By the same argument with the trace pairing, we extend the coordinate rows to $p_a\colon W \to G_J$ with $s(p_a)\geq -c$.
Schur's lemma gives $u_J\circ p_a\circ x_b = \delta_{ab}\id_J/\dim J$ for columns of the same type, and zero across different types.
Thus, $\sum_{J,a}(\dim J)(x_a\circ u_J\circ p_a)$ is the required projection.

Let $U,V$ be words and let $x\in UT^nV\subset UX^nV$.
We claim that applying $\ell^{\otimes n}$ to the middle factors increases $\alpha$ by at least $n\delta$.
By duality, we move all the factors in the target of $f_x\circ u$ except one $X$ to the source.
We then apply the assumed inequality and the inverse of the duality isomorphism.
Repeating this procedure, we obtain the claim.

We now compare two filtrations.
Let $W$ be a finite-dimensional vector space with a norm $\gamma$.
We give $\det W = \bigwedge^{\dim W}W$ the norm for which the exterior product of an orthonormal basis has value zero.
This is well defined, since the determinant of a change of orthonormal basis has valuation zero.
We write $v(\gamma)$ for the value of a fixed nonzero vector in $\det W$, or $v(W)$ if $\gamma$ is understood.
In an exact sequence $0 \to U \to W \to W/U \to 0$, we use compatible vectors under $\det W \cong \det U\otimes \det(W/U)$.
Extending an orthonormal basis of $U$ shows $v(W) = v(U)+v(W/U)$ for the restriction and quotient norms.
In particular, for $\gamma\geq \gamma'$ the difference $v(\gamma)-v(\gamma')$ is nonnegative and cannot increase on restriction or passage to a quotient.
For subspaces $A,B'$ of a normed space $W$ put
\[\Theta := v(A+B')+v(A\cap B')-v(A)-v(B')\geq 0.\]
Indeed, $\Theta$ is the difference between the determinant values for the restriction norm on $A+B'$ and the quotient norm induced by addition $A\oplus B'\to A+B'$,
in that order.
The kernel is the diagonal copy of the intersection up to a sign.
Consider the two filtrations $0 \subset A \subset W$ and $0 \subset B' \subset W$.
We first form the successive quotients for one filtration and then those of the other filtration induced on each of them.
With compatible reference vectors, changing from $A$ first to $B'$ first gives the following changes in the determinant norms:
\[\begin{array}{c@{\quad}c@{\quad}c@{\quad}c}
    A\cap B' & A/(A\cap B') & B'/(A\cap B') & W/(A+B') \\ \hline
    0        & +\Theta     & -\Theta    & 0
\end{array}
\]
The second entry is $[v(A+B')-v(B')]-[v(A)-v(A\cap B')]$.

Let $n\geq 1$ and put $\Xi := \bigoplus_{0\leq j<n}X^j$.
We filter $\Xi$ by partial sums and refine each step $X^j$ by $T^j \subset X^j$.
For $m\geq 1$, we consider the following tensor product:
\[P_1\cdots P_m\ \big|\ (P_m^*\Xi_m)\cdots(P_1^*\Xi_1),\]
where subscripts denote copies.
We compare $\alpha$ with the projective tensor product of the two norms $\alpha$ on the factors to the left and right of the bar.
For $i=1,\ldots,m$ in order, we use the filtration on $\Xi_i$, then those given by $K_i\subset P_i$ and $S_i\subset P_i^*$, in either order.
The successive subquotients are tensor products of the respective subquotients of the factors.
We give them the induced norms.
For the product norm,
using the two filtrations in either order gives the same norm: restriction and passage to a quotient on one factor commute with projective tensor products by adapted bases.

For a nonzero subquotient $W$ with norms $\gamma_W,\gamma_W'$ induced by $\alpha$ and the product norm, respectively, put
\[D(W) := \frac{v(\gamma_W)-v(\gamma_W')}{\dim W}.\]
By \eqref{eq:tensor-comparison}, we have $|D(W)|\leq C_0$.
By additivity, at each refinement,
the mean of $D$ on the resulting subquotients weighted by their relative dimensions is equal to the value before refinement.
Let $W_0$ be the entire tensor product.
For $i=1,\ldots,m$, we refine $W_{i-1}$ as above.
On each resulting nonzero subquotient, we take the larger of the two values of $D$ for the two orders of the $K_i,S_i$ filtrations.
On the part corresponding to $T^j$ in $\Xi_i$,
the table shows that the sum weighted by dimensions increases by $\Theta$: the positive change is retained and the negative one discarded.
The mean on this part thus increases by $\theta_{i,j}$,
where $\theta_{i,j}$ is $\Theta$ for the norm induced by $\alpha$ divided by the dimension of that part.
All other contributions are nonnegative.
Thus, we can take a subquotient $W_i$ and an order for which $D(W_i)$ is at least the new mean.
Then
\[D(W_i)-D(W_{i-1})\geq \sum_{0\leq j<n}\frac{(\dim T)^j}{\dim\Xi}\theta_{i,j}.\]
Since $D(W_m)-D(W_0)\leq 2C_0$, summing gives an index $i$ for which, with the same preceding choices of subquotients for all $j$,
\begin{equation}\label{eq:flag-bound}
\sum_{0\leq j<n}(\dim T)^j\theta_{i,j} \leq 2C_0\dim\Xi/m.
\end{equation}

We fix such an $i$.
Put $Z := P_{i+1}\cdots P_m(P_m^*\Xi_m)\cdots(P_{i+1}^*\Xi_{i+1})$, where $Z=\mathbf{1}$ if $i=m$.
We move $Z$ to the far right by $c_{Z,-}$.
This is an isometry preserving the filtrations used through step $i$, by naturality in the second variable.
We retain only the choices through step $i-1$.
We write $\mathsf{L},\mathsf{R}$ for the corresponding subquotients to the left of $P_i$ and to the right of $\Xi_i$, excluding $Z$.
We use the induced norm on $\mathsf{L}(-)\mathsf{R} Z$ with a variable middle factor.
Maps of the middle factor preserve the subspaces defining the preceding subquotients.
We may use each summand of $\Xi$ separately since its inclusion and projection are integral.

For $0\leq j\leq n$, we give $D_j := \mathsf{L}(T^j)\mathsf{R} Z$ the restriction $\alpha_j$ of the norm on $\mathsf{L}(X^j)\mathsf{R} Z$.
For $0\leq j<n$, put $A := \mathsf{L}(KP^*T^j)\mathsf{R} Z$ and $B' := \mathsf{L}(PST^j)\mathsf{R} Z$ in $\mathsf{L}(PP^*T^j)\mathsf{R} Z$.
For these two subspaces $\Theta_j = (\dim P)^2\dim(D_j)\theta_{i,j}$.
Let $h\colon D_j \to A+B'$ be the map given by inserting $\coev_P$.
This map is integral with respect to the ambient norm.
In any decomposition $h(v) = a+b'$ in these two spaces,
applying $q$ shows $b'\in D_{j+1}$ and $p_j b'=v$, where $p_j$ contracts the first $T$ by $\ell$.
Let $\beta$ be the quotient norm induced by addition onto $A+B'$, and write $h^*\beta = \beta\circ h$.
The quotient norm $(p_j)_*\alpha_{j+1}$ on $D_j$ thus satisfies $(p_j)_*\alpha_{j+1}\geq h^*\beta$.
Moreover,
\[v(\alpha_j)-v(\min(\alpha_j,h^*\beta))\leq \Theta_j.\]
Restriction along $h$ cannot increase the determinant difference, and for norms $a,b\leq g$ one has $v(a)-v(\min(a,b))\leq v(g)-v(b)$ by the diagonal in $(V,a)\oplus (V,b)$: the quotient by the diagonal,
identified with $V$ by the map $V\oplus V \to V;\; (x,y)\mapsto x-y$, has norm at most $g$.

We pass to the successive quotients down to $D_0$.
Since the determinant differences cannot increase, for $\pi := p_0\circ \cdots\circ p_{n-1}$
we have $v(\pi_*\alpha_n)\geq v(\alpha_0)-\sum_{j=0}^{n-1}\Theta_j$.
On the other hand, we have $\alpha_0(\pi v)\geq \alpha_n(v)+n\delta-c$.
To see this, note that the successive restrictions and quotients on the outer factors give a single subquotient with its quotient norm: for a subspace of a quotient,
taking its inverse image does not change the sets of representatives of its vectors.
Thus, for $v\in D_n$, we may choose a representative of value $\alpha_n(v)$ with middle factor $X^n$.
We apply a single projection of $X^n$ onto $T^n$ of $s$-value at least $-c$.
It preserves both subspaces defining the subquotient and induces the identity on $D_n$.
The resulting representative has middle factor $T^n$, so the estimate for $\ell^{\otimes n}$ applies.
Therefore,
\[n\delta-c\leq \frac{\sum_j\Theta_j}{\dim D_0} \leq (\dim P)^2\,2C_0\dim\Xi/m.\]
Taking $n$ such that $n\delta>c$ and letting $m$ tend to infinity, we obtain a contradiction.
This proves \eqref{eq:scalar-lift}.
\end{proof}

\section{A trace calculation and divisibility}\label{sec:trace-final}
\subsection{The product category and a partial trace}
In this section, we return to the original Hopf algebra $H$ over the field constructed in Lemma~\ref{lem:all-norms}.
Put $C := \Rep(H)$ and $\mathcal{K} := Z(C)$. We denote by $F \colon \mathcal{K} \to C$ the forgetful functor.
We apply Lemma~\ref{lem:all-maps} to the following categories:
\[E := C \boxtimes C^{\mathrm{op} \otimes} \simeq \Rep(H \otimes H^{\mathrm{cop}}),\qquad \mathcal{L} := \mathcal{K} \boxtimes \mathcal{K}^{\mathrm{op} \otimes}.\]
Here we reverse only the order of the tensor product and not the arrows.
For the equivalence of the second factor with the representation category of $H^{\mathrm{cop}}$,
we use the ordinary flip as the tensor constraint.
Consider the functor $\mathcal{L}\to E$ which forgets the central structures on both factors.
The half-braiding in the second factor is the inverse of the original half-braiding, with the tensor order reversed.
This central functor is dominant since the restriction of the regular module of $D(H)$ contains $H$ as a direct summand and the same argument applies to both factors.

For words of different lengths, we insert copies of the unit object.
Since the unit isomorphisms are integral in both directions, this does not change the norms.
On the Hom spaces of words of pairs in $\mathcal{L}$,
we use the projective tensor product $r_{\mathcal{L}}$ of the two norms $r$ of \eqref{eq:central-trace-gap}, reversing the second word.
The structural bounds and superadditivity for composition and tensoring hold first on elementary tensors and
then on sums by the projective norm.
The trace pairing and its inverse tensor are external products, so $0\leq r_{\mathcal{L}}^\#-r_{\mathcal{L}}\leq 4\nu N$.
By a word in $E$ we mean the image of a specified finite direct sum of tensor products of simple objects in $\mathcal{L}$.
Thus, \eqref{eq:norm-estimates} gives norms $s_E$ on all $E$-maps between words.
In particular,
\begin{equation}\label{eq:product-norms}
s_E(F(a)\boxtimes F(b)) \geq r(a)+r(b),\qquad s_E(f \otimes g) = s_E(f)+s_E(g).
\end{equation}
We do not need to identify the norms after applying the forgetful functor with projective tensor norms.
We may apply \eqref{eq:scalar-lift} with $E$ in place of $C$.

We now prove the following proposition.
\begin{proposition}[A bound for the partial trace]\label{prop:bounded-iterate}
Let $X$ be a word in $E$ and let $B$ be a nonzero object of $E$.
For a morphism $L\colon XB\to B$ in $E$, put $L_{[0]} := \id_B$ and $L_{[j+1]} := L\circ (\id_X \otimes L_{[j]}) \colon X^{j+1}B \to B$.
Let $W$ be a word and let $p\colon W\to B$ and $i\colon B\to W$ be morphisms such that $p \circ i = \id_B$.
Then, for every $m\geq 1$, we have
\begin{equation}\label{eq:partial-trace}
m\,s_E(\ptr_B L) \geq s_E(A_m),\qquad A_m := i\circ L_{[m]}\circ (\id_{X^m} \otimes p).
\end{equation}
Here $\widetilde{\ev}_B \colon BB^*\to \mathbf{1}$ denotes the right evaluation and
\[\ptr_B L = \widetilde{\ev}_B\circ (L\otimes \id_{B^*})\circ (\id_X\otimes \coev_B) \colon X \to \mathbf{1}.\]
\end{proposition}
\begin{proof}
Let $m$ be fixed.
If $A_m\neq 0$, we take $\lambda\neq 0$ such that $\nu\lambda = s_E(A_m)/m$.
If $A_m=0$, we take any nonzero $\lambda$.
Put
\[P := \bigoplus_{j=0}^{m-1}X^j W,\qquad q_j := \lambda^{-j}L_{[j]}\circ (\id_{X^j}\otimes p) \colon X^jW \longrightarrow B.\]
Since $q_0=p$, the map $q := (q_0,\ldots,q_{m-1}) \colon P \to B$ is surjective.
We define $M\colon XP\to P$ as follows.
For $0\leq j<m-1$, the restriction to the $j$-th summand is $\lambda$ times the identity map to the $(j+1)$-st summand.
On the last summand, we take $\lambda^{-(m-1)}A_m$ with image in the summand indexed by $0$.
Then $q\circ M = L\circ (\id_X\otimes q)$ and $s_E(M)\geq \nu\lambda$.

By \eqref{eq:scalar-lift}, for any $\epsilon>0$ there are a word $Y$,
a map $t_0\colon Y \to PB^*$ and a nonzero $a \colon Y \to \mathbf{1}$ such that
\[t = (\id_P \otimes q^*)\circ t_0,\qquad (q\otimes \id_{B^*})\circ t_0 = \coev_B\circ a,\qquad s_E(t)>s_E(a)-\epsilon.\]
By the naturality of the evaluation and the two identities involving $q$, we have
\begin{align*}
\widetilde{\ev}_P\circ (M\otimes \id_{P^*})\circ (\id_X \otimes t) &= \widetilde{\ev}_B\circ ((q\circ M)\otimes \id_{B^*})\circ (\id_X \otimes t_0) \\
                                                                   &= (\ptr_B L) \otimes a.
\end{align*}
Note that we do not use the braiding here.
We apply the norm only to morphisms between words and, in particular, not to $q$ or $t_0$.
Thus, by \eqref{eq:product-norms}, we have
\[s_E(\ptr_B L)+s_E(a) \geq s_E(M)+s_E(t)>\nu\lambda+s_E(a)-\epsilon.\]
Letting $\epsilon$ tend to zero, we obtain the desired inequality if $A_m\neq 0$.
If $A_m=0$, we may take $\nu\lambda$ arbitrarily large, and hence the partial trace is zero.
\end{proof}

In particular, if $s_E(A_m)$ is bounded below independently of $m$, then \eqref{eq:partial-trace} gives $s_E(\ptr_B L)\geq 0$.

\subsection{The diagonal object}
We regard $C$ as a left $E$-module category by $(A\boxtimes A')\cdot Z = AZA'$.
We define the \emph{diagonal object} $B$ as follows:
\[B := \bigoplus_{J\in \operatorname{Irr}C}J \boxtimes J^*, \qquad d_B = N.\]
Let $\beta \colon B\cdot\mathbf{1} \to \mathbf{1}$ be the sum of the right evaluations.
For each $R\in E$ the map
\[\Hom_E(R,B) \longrightarrow \Hom_C(R\cdot\mathbf{1},\mathbf{1}) ;\; g \longmapsto \beta\circ(g\cdot\mathbf{1})\]
is an isomorphism.
It suffices to check this for each simple object $R$, in which case the assertion is immediate.
For $U\in C$, put $X_U := U^*\boxtimes U$.
We define $L_U \colon X_U B \to B$ by
\[\beta\circ (L_U\cdot\mathbf{1}) = \ev_U\circ (\id_{U^*} \otimes \beta\otimes \id_U) \colon U^*(B\cdot\mathbf{1})U \to \mathbf{1}.\]
Then $X_U^m = X_{U^m}$ and $(L_U)_{[m]} = L_{U^m}$.
This follows by evaluating the iterate against $\beta$, which gives the nested evaluation for $U^m$.
Note that we use the opposite tensor order here.

We apply Proposition~\ref{prop:bounded-iterate} to this morphism.
\begin{lemma}\label{lem:diagonal-bounded}
    Let $V$ be a word in $\mathcal{K}$ and put $U := FV$.
    Then $s_E(\ptr_B L_U)\geq 0$.
\end{lemma}
\begin{proof}
Let $p\colon W\to B$ be an epimorphism from a word $W$ and let $i$ be a section of $p$.
For each simple object $Y$, we take an $r$-orthonormal basis of columns $b\colon Y\to V^m$ and the composition-dual rows $p_b$.
Since $r^\#(p_b) = \nu d_Y$, \eqref{eq:central-trace-gap} gives a uniform lower bound on $r(p_b)$.
Moreover, by duality using the evaluations and coevaluations, we have $r(b^*) = r(b)$.
We claim that
\begin{equation}\label{eq:simple-resolution}
L_{U^m} = \sum_{Y,b} L_{FY}\circ \big((F(b)^*\boxtimes F(p_b))\otimes \id_B\big).
\end{equation}
To see this, apply the above isomorphism with $R=X_{U^m}B$ to both sides of \eqref{eq:simple-resolution}.
On the right-hand side, this inserts $\sum_{Y,b}F(b)\circ F(p_b) = \id_{U^m}$ in the evaluation of $U^m$.
Thus, we have
\[A_m = \sum_{Y,b}i\circ L_{FY}\circ (\id_{X_{FY}} \otimes p)\circ \big((F(b)^*\boxtimes F(p_b))\otimes \id_W\big).\]
The maps $i\circ L_{FY}\circ (\id_{X_{FY}} \otimes p) \colon X_{FY}W \to W$ form a fixed finite list.
By \eqref{eq:product-norms} the maps $(F(b)^*\boxtimes F(p_b))\otimes \id_W \colon X_{U^m}W \to X_{FY}W$ have $s_E$-values at least $r(b^*)+r(p_b)\geq \nu d_Y-2\nu N$.
Therefore, by superadditivity for composition and the ultrametric inequality, $s_E(A_m)$ is bounded below independently of $m$.
The assertion follows from \eqref{eq:partial-trace}.
\end{proof}

We now prove the following theorem on the dimensions of simple $H$-modules.
\begin{theorem}\label{thm:kaplansky-six}
Let $H$ be a finite-dimensional semisimple Hopf algebra over an algebraically closed field $\Bbbk$ of characteristic zero.
For every simple left $H$-module $V$, we have
\[\dim_{\Bbbk} V \mid \dim_{\Bbbk} H.\]
\end{theorem}
\begin{proof}
We first consider $V = F(\widetilde V)$ for a word $\widetilde V$ in $\mathcal{K}$.
Here $V$ need not be simple.
Put $U := V^*V$, $P := V\boxtimes \mathbf{1}$, $Q := \mathbf{1}\boxtimes V$ and $R := \ptr_B L_U \colon X_U \to \mathbf{1}$.
Since $U$ is again the image of a word, we have $s_E(R)\geq 0$ by Lemma~\ref{lem:diagonal-bounded}.
Using $X_U = P^*PQQ^*$, we define the following morphism:
\[T \colon PQ\overset{\coev_P\otimes \id_{PQ} \otimes \widetilde{\coev}_Q}{\longrightarrow} P X_U Q\overset{\id_P \otimes R\otimes \id_Q}{\longrightarrow} PQ.\]
Since both coevaluations are structural maps, we have $s_E(T)\geq 0$.

Let $(v_b)_b$ be a basis of $V$ and $(v_b^*)_b$ its dual basis.
For $f,g \in \End_C(V)$, consider the morphisms
\begin{align*}
\xi_f &\colon U \to \mathbf{1} ;\; \eta\otimes v \mapsto \eta(f(v)), \\
  u_g &\colon \mathbf{1} \to U ;\; 1 \mapsto \sum_b v_b^*\otimes g(v_b).
\end{align*}
The targets of the two coevaluations are $PP^*$ and $Q^*Q$, respectively.
In both cases, the ordinary tensor order in the nontrivial factor is $VV^*$.
Thus, taking the trace against $f\boxtimes g$ gives the inputs $\xi_f^* = \sum_a v_a^*\otimes f(v_a)$ and $u_g$ of $R$.
It follows that
\[\Tr_{PQ}\big((f \boxtimes g)\circ T\big) = R(\xi_f^*\boxtimes u_g) = N\Tr_V(f\circ g).\]
By evaluating against $\beta$ and using representability, we have $L_U\circ ((\xi_f^*\boxtimes u_g)\otimes \id_B) = \xi_f(u_g)\id_B$.
The last equality follows since $d_B=N$.
The trace pairing on $\End_E(PQ) = \End_C(V)^{\otimes 2}$ is the product of the nondegenerate trace pairings.
Hence, for any trace-dual bases $f_j,g_j$ of $\End_C(V)$, we have $T = N\sum_j f_j\boxtimes g_j$.

We write $V=\bigoplus_J J\otimes M_J$, where $J$ is simple and $M_J$ is its multiplicity space.
On the $J$-block, the trace-dual of the matrix unit $E_{ab}$ of $\End(M_J)$ is $E_{ba}/d_J$, where $d_J = \dim J$.
Thus, the action of $T$ on the multiplicity space of $J\boxtimes J$ in $PQ$ is given by
\[\frac{N}{d_J}\sum_{a,b} E_{ab} \otimes E_{ba} = \frac{N}{d_J}\operatorname{flip}_{M_J,M_J}.\]
In particular, if $M_J\neq 0$, then $N/d_J$ is an eigenvalue of $T$.

We show that every eigenvalue of $T$ has nonnegative valuation.
Since $s_E(T^m) \geq 0$ for all $m$, the entries of the matrices of $T^m$ with respect to a fixed basis are bounded.
Applying these powers to an eigenvector, we obtain the assertion.
Since $F$ is dominant, for each simple object $J$ we can take $V$ such that $M_J\neq 0$.
Thus, $\nu d_J \leq \nu N$ for every prime number $p$, and hence $d_J\mid N$.
Therefore, the assertion holds over the original field by Lemma~\ref{lem:reduce-field}.
The proof is done.
\end{proof}


\begin{thebibliography}{99}

\bibitem{carqueville-rt}
N.~Carqueville, V.~Mulevi\v{c}ius, I.~Runkel, G.~Schaumann and D.~Scherl,
\textit{Reshetikhin--Turaev TQFTs close under generalised orbifolds},
Commun. Math. Phys. \textbf{405} (2024), no.~10, article~242.
\href{https://doi.org/10.1007/s00220-024-05068-6}{doi:10.1007/s00220-024-05068-6}.
\href{https://arxiv.org/abs/2109.04754}{arXiv:2109.04754}.

\bibitem{coulembier-exact}
K.~Coulembier, M.~Stroi\'nski and T.~Zorman,
\textit{Simple algebras and exact module categories},
\href{https://arxiv.org/abs/2501.06629v2}{arXiv:2501.06629v2}.

\bibitem{dmno-witt}
A.~Davydov, M.~M\"uger, D.~Nikshych and V.~Ostrik,
\textit{The Witt group of non-degenerate braided fusion categories},
J. Reine Angew. Math. \textbf{677} (2013), 135--177.
\href{https://doi.org/10.1515/crelle.2012.014}{doi:10.1515/crelle.2012.014}.
\href{https://arxiv.org/abs/1009.2117v2}{arXiv:1009.2117v2}.

\bibitem{esnault-groechenig}
H.~Esnault and M.~Groechenig,
\textit{Cohomologically rigid local systems and integrality},
Selecta Math. (N.S.) \textbf{24} (2018), no.~5, 4279--4292.
\href{https://doi.org/10.1007/s00029-018-0409-z}{doi:10.1007/s00029-018-0409-z}.
\href{https://arxiv.org/abs/1711.06436v3}{arXiv:1711.06436v3}.

\bibitem{etingof-vafa}
P.~Etingof,
\textit{On Vafa's theorem for tensor categories},
Math. Res. Lett. \textbf{9} (2002), no.~5, 651--657.
\href{https://doi.org/10.4310/MRL.2002.v9.n5.a8}{doi:10.4310/MRL.2002.v9.n5.a8}.
\href{https://arxiv.org/abs/math/0207007}{arXiv:math/0207007}.

\bibitem{etingof-gelaki-lifting}
P.~Etingof and S.~Gelaki,
\textit{On finite-dimensional semisimple and cosemisimple Hopf algebras in positive characteristic},
Int. Math. Res. Not. \textbf{1998}, no.~16, 851--864.
\href{https://doi.org/10.1155/S107379289800052X}{doi:10.1155/S107379289800052X}.
\href{https://arxiv.org/abs/math/9805106v4}{arXiv:math/9805106v4}.


\bibitem{eno-fusion}
P.~Etingof, D.~Nikshych and V.~Ostrik,
\textit{On fusion categories},
Ann. of Math. (2) \textbf{162} (2005), no.~2, 581--642.
\href{https://doi.org/10.4007/annals.2005.162.581}{doi:10.4007/annals.2005.162.581}.
\href{https://arxiv.org/abs/math/0203060v11}{arXiv:math/0203060v11}.

\bibitem{eno-wgt}
P.~Etingof, D.~Nikshych and V.~Ostrik,
\textit{Weakly group-theoretical and solvable fusion categories},
Adv. Math. \textbf{226} (2011), no.~1, 176--205.
\href{https://doi.org/10.1016/j.aim.2010.06.009}{doi:10.1016/j.aim.2010.06.009}.
\href{https://arxiv.org/abs/0809.3031v2}{arXiv:0809.3031v2}.


\bibitem{franjou-kallen}
V.~Franjou and W.~van der Kallen,
\textit{Power reductivity over an arbitrary base},
Doc. Math., Extra Volume Suslin (2010), 171--195.
\href{https://doi.org/10.4171/DMS/5/5}{doi:10.4171/DMS/5/5}.
\href{https://arxiv.org/abs/0806.0787v2}{arXiv:0806.0787v2}.


\bibitem{godfard-rigidity}
P.~Godfard,
\textit{Rigidity of $\mathrm{SU}(2)$ and $\mathrm{SO}(3)$ quantum representations of mapping class groups at prime levels},
\href{https://arxiv.org/abs/2511.19795v1}{arXiv:2511.19795v1}.

\bibitem{godfard-semisimplicity}
P.~Godfard,
\textit{Semisimplicity of conformal blocks},
J. Reine Angew. Math., published online 20 October 2026.
\href{https://doi.org/10.1515/crelle-2026-0095}{doi:10.1515/crelle-2026-0095}.
\href{https://arxiv.org/abs/2507.06318v2}{arXiv:2507.06318v2}.


\bibitem{hansen}
S.~K.~Hansen,
\textit{Reshetikhin--Turaev invariants of Seifert $3$-manifolds and a rational surgery formula},
Algebr. Geom. Topol. \textbf{1} (2001), no.~2, 627--686.
\href{https://doi.org/10.2140/agt.2001.1.627}{doi:10.2140/agt.2001.1.627}.
\href{https://arxiv.org/abs/math/0111057}{arXiv:math/0111057}.



\bibitem{kaplansky-bialgebras}
I.~Kaplansky,
\textit{Bialgebras},
Lecture Notes in Mathematics,
Department of Mathematics, University of Chicago, Chicago, IL, 1975.


\bibitem{kassel-turaev}
C.~Kassel and V.~Turaev,
\textit{Braid groups},
Graduate Texts in Mathematics, vol.~247, Springer, New York, 2008.
\href{https://doi.org/10.1007/978-0-387-68548-9}{doi:10.1007/978-0-387-68548-9}.


\bibitem{lr-semisimple}
R.~G.~Larson and D.~E.~Radford,
\textit{Semisimple cosemisimple Hopf algebras},
Amer. J. Math. \textbf{110} (1988), no.~1, 187--195.
\href{https://doi.org/10.2307/2374545}{doi:10.2307/2374545}.

\bibitem{lr-cosemisimple}
R.~G.~Larson and D.~E.~Radford,
\textit{Finite-dimensional cosemisimple Hopf algebras in characteristic $0$ are semisimple},
J. Algebra \textbf{117} (1988), no.~2, 267--289.
\href{https://doi.org/10.1016/0021-8693(88)90107-X}{doi:10.1016/0021-8693(88)90107-X}.


\bibitem{meir-git}
E.~Meir,
\textit{Semisimple Hopf algebras via geometric invariant theory},
Adv. Math. \textbf{311} (2017), 61--90.
\href{https://doi.org/10.1016/j.aim.2017.02.020}{doi:10.1016/j.aim.2017.02.020}.
\href{https://arxiv.org/abs/1506.00314v2}{arXiv:1506.00314v2}.



\bibitem{turaev-quantum}
V.~G.~Turaev,
\textit{Quantum invariants of knots and 3-manifolds},
De Gruyter Studies in Mathematics, vol.~18, 3rd revised ed., De Gruyter, 2016.
\href{https://doi.org/10.1515/9783110435221}{doi:10.1515/9783110435221}.


\bibitem{turaev-virelizier}
V.~Turaev and A.~Virelizier,
\textit{On two approaches to 3-dimensional TQFTs},
\href{https://arxiv.org/abs/1006.3501v5}{arXiv:1006.3501v5}.






\end{thebibliography}
\end{document}